\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.22in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx}
\usepackage[final]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,64,90}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={Sharp denominators and integral coordinates for Drinfeld associators}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\allowdisplaybreaks[2]
\title{\vspace{-2.7em}\bfseries\color{ink}Sharp denominators and integral coordinates for Drinfeld associators}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
We determine the least common denominator attainable in every even degree of a rational Drinfeld associator of parameter one. A single even associator attains all the minima, and every truncation satisfying the sharper bounds of Alekseev, Podkopaeva and \v{S}evera lifts within those bounds. We compute the additive span of the coefficients in each degree as a sum of divided power monomials. This classifies all denominator sequences permitting lifting and gives an exact formula for the nonarchimedean coefficient radius. The natural associators are precisely those maximizing this radius at every prime. We compare scaled and unscaled integral group models, count their points and lifting images over finite local rings, and bound the nilpotence class after reduction. For the reduced Kontsevich integral and its logarithm we prove denominator bounds for all crossing differences. In two consecutive degrees at each odd prime the resulting congruences are determined by the value on a trefoil and the knot invariants of types two and three.
\end{abstract}

\section{The sharp bound}

Rational Drinfeld associators exist, but their coefficients cannot all be integers when the parameter is one. In degree two the obstruction is \(1/24\). In higher degrees the shuffle identities amplify such obstructions by factorials. The same factorials govern the construction of an associator with no further losses.

Write \(v_p(p)=1\), and put
\[
 q_p(m)=\left\lfloor\frac{m}{p-1}\right\rfloor,\qquad
 a_p(m)=q_p(m)+v_p(q_p(m)!),\qquad
 D(m)=\prod_p p^{a_p(m)} .
\]
Here \(m\ge0\) and \(D(0)=1\). We call a series \(D\)-bounded if the coefficients in degree \(m\) belong to \(D(m)^{-1}\mathbb Z\), or to \(D(m)^{-1}\mathbb Z_p\) in the local version. An even series has zero odd components. We write \([w]F\) for a word coefficient.

\begin{theorem}\label{thm:sharp}
For a rational Drinfeld associator \(\Phi\) of parameter one, the least common denominator of the coefficients of \(\Phi_{2n}\) is a multiple of \(D(2n)\) for every \(n\ge1\). There exists a rational even associator attaining equality for all \(n\). Every \(D\)-bounded truncation through degree \(k\) extends to a \(D\)-bounded associator, both over \(\mathbb Q\) and over \(\mathbb Q_p\). An even truncation admits an even extension.
\end{theorem}

Alekseev, Podkopaeva and \v{S}evera \cite[Theorems 3.4 and 4.2, Remark 4.2]{APS} obtained local existence for the exponents \(a_p\), indicated rational existence, and proved lifting for the larger exponents
\[
 b_p(m)=\left\lfloor\frac{pm}{(p-1)^2}-\frac{1}{p-1}\right\rfloor\qquad(m>0).
\]
They left lifting for \(a_p\) open. The iterative construction of rational associators goes back to Drinfeld \cite{Dr}, see also Bar-Natan \cite{BNAssoc}. The extra constraint here is to preserve the smaller coefficient lattices through every stage, starting with an arbitrary permitted prefix. We use the local fixed point input of \cite{APS} and correct one homogeneous degree at a time. The resulting exponentials have a factorial cost that can be paid within \(D\), even without an estimate for a logarithm mixing several homogeneous degrees.

\subsection{The main consequences}

A second question is whether a proposed sequence of denominators is stable under lifting. Theorem~\ref{thm:criterion} answers this when the bounds respect products. Theorem~\ref{thm:profile} and Corollary~\ref{cor:any} remove that requirement. Their central assertion is an equality of additive subgroups. Having chosen an even base point and an ordered integral basis of the homogeneous Grothendieck--Teichm\"uller Lie lattice, write \(X_i\) for the successive exponential parameters and \(m_i\) for their weights. In degree \(d\) the coefficients of the resulting series span precisely the same module as
\[
 \frac{1}{D(2n)}\prod_i\frac{X_i^{\alpha_i}}{\alpha_i!},
 \qquad 2n+\sum_i m_i\alpha_i=d .
\]
Every single term on this list therefore constrains every proposed lift with those coordinates. Setting all undetermined parameters to zero attains the strongest bounds that are simultaneously possible for a prescribed prefix.

Over a \(p\)-adic field, taking the maximum absolute value turns the module identity into a formula for the radius and the behavior at its boundary. Theorem~\ref{thm:prescribe} constructs one rational series with prescribed radii at all primes. Section~\ref{sec:finite} gives a finite extension test for a prefix when the allowed valuations have eventually periodic deviations from a linear function. Section~\ref{sec:index} shows that the sharper bounds select a set of measure zero among the points of maximal radius. A more precise oscillation statement in Theorem~\ref{thm:oscillation} uses the rational rank identity stated there. No assertion of numerical period independence is used.

The geometry depends on whether one first multiplies the word functions by the allowed denominators. The scaled closures in Section~\ref{sec:models} are smooth, whereas unscaled coordinates retain the higher divided powers in the special fibre. Sections~\ref{sec:unscaled-local} and~\ref{sec:dual} describe this distinction on finite rings and on graded distributions. In Section~\ref{sec:reduction} the cost of a carry in a digit expansion bounds the length of nontrivial commutators. Finally, in Section~\ref{sec:knots} a selected crossing in an alternating difference saves one degree in the denominator estimate. Combining this saving with the low-degree symbols of knot invariants gives the two trefoil congruences.

\subsection{Conventions and the depth-one coefficients}

We use the conventions of \cite[\S3.1]{APS}. Over a characteristic zero field, \(\Phi\) is group-like in the completed free associative algebra on the primitive letters \(x,y\), with zero linear term. It obeys \(\Phi(x,y)\Phi(y,x)=1\), the hexagon
\begin{equation}\label{eq:hex}
 e^{x/2}\Phi(z,x)e^{z/2}\Phi(y,z)e^{y/2}\Phi(x,y)=1,\qquad z=-x-y,
\end{equation}
and the pentagon
\begin{align*}
 &\Phi(t_{12},t_{23}+t_{24})\Phi(t_{13}+t_{23},t_{34})\\
 &\hspace{1em}=\Phi(t_{23},t_{34})\Phi(t_{12}+t_{13},t_{24}+t_{34})\Phi(t_{12},t_{23}).
\end{align*}
The symmetric symbols \(t_{ij}\) satisfy \([t_{ij},t_{ik}+t_{jk}]=0\) and \([t_{ij},t_{kl}]=0\) for distinct indices in each relation. A truncation satisfies the identities through the prescribed total degree.

\begin{lemma}\label{lem:depth}
With \(u/(e^u-1)=\sum_{j\ge0}B_j u^j/j!\), every such associator satisfies
\[
 [x^{2j-1}y]\Phi=\frac{B_{2j}}{2(2j)!}\qquad(j\ge1).
\]
In particular \([xy]\Phi=1/24\).
\end{lemma}
\begin{proof}
Set \(x=\operatorname{diag}(u,0)\), \(y=E_{12}\). In these matrices any term containing two copies of \(y\) vanishes and the substitution is well defined coefficientwise. Write
\(\Phi(x,y)=1+f(u)y\), \(\Phi(z,x)=1+g(u)y\).
The commutator ideal of the upper triangular Lie algebra is abelian. Thus the Lie series \(\log\Phi(X,Y)\) on such pairs has the form
\(h(\operatorname{ad}X,\operatorname{ad}Y)[X,Y]\).
Indeed every nonvanishing iterated commutator is obtained by successive adjoint actions on a simple bracket, and the two actions commute there. Antisymmetry permits replacing \(h\) by its symmetrization. The logarithm squares to zero as a matrix. Consequently \(g(u)=u h(-u,u)\) is odd, \(f(u)=u h(u,0)\), and \(\Phi(y,z)=1-f(-u)y\).

The upper right entry of \eqref{eq:hex} gives
\[
 e^{u/2}g(u)-\frac{e^{u/2}-1}{u}-f(-u)+\frac12+f(u)=0.
\]
Adding the equation at \(-u\) gives \(g(u)=1/u-1/(2\sinh(u/2))\).
Substitution yields \(f(u)-f(-u)=\tfrac12\coth(u/2)-1/u\).
Only words \(x^a y\) contribute to the upper right entry of \(\Phi(x,y)\). Comparing coefficients proves the formula.
\end{proof}

\subsection{Compulsory divisors}

The coefficient functional of a group-like series is a character for the shuffle product. For a nonempty word \(w\) its \(j\)-fold shuffle power divided by \(j!\) has integral word coefficients. Indeed, permuting the labels of the \(j\) copies acts freely on interleavings and preserves the output word. The multinomial formula extends this observation to every integral linear combination of nonempty words. Thus if \(c\) is an integral combination of coefficients of degree \(m>0\), then \(c^j/j!\) is an integral combination of coefficients of degree \(jm\).

For odd \(p\), put \(k=q_p(2n)\), \(2a=2n-k(p-1)\).
By Lemma~\ref{lem:depth} and the von Staudt--Clausen theorem, \(c=[x^{p-2}y]\Phi\) has \(v_p(c)=-1\). The needed special case follows directly by inverting \((e^u-1)/u\). Below degree \(p-1\) its coefficients are \(p\)-integral, and in degree \(p-1\) its coefficient is \(1/p!\). The coefficient of the reciprocal in that degree therefore has valuation \(-1\), unchanged by the factor \(1/2\). The degree \(2n\) combination
\[
 \frac{c^k}{k!}([xy]\Phi)^a
\]
has valuation \(-a_p(2n)\), since \(a=0\) for \(p=3\) and \(1/24\) is a unit for \(p\ge5\). At two use \(([xy]\Phi)^n/n!\), of valuation
\(-3n-v_2(n!)=-a_2(2n)\).
This proves the lower bound in Theorem~\ref{thm:sharp} separately at every prime, including for local associators.

\section{Lifting by homogeneous corrections}\label{sec:lifting}

All series under consideration here have zero linear term. Thus we may take \(S=\{0,2,3,\ldots\}\) or \(S=\mathbb Z_{\ge0}\). Let \(W(0)=1\) and let \(W(m)\), \(m\in S\), be positive integers satisfying
\begin{equation}\label{eq:super}
 W(i)W(j)\mid W(i+j)\qquad(i,j\in S).
\end{equation}
Use the same convention for \(W\)-boundedness as for \(D\). The sequence \(D\) satisfies \eqref{eq:super} by superadditivity of the floors and of \(v_p(n!)\).

\begin{lemma}\label{lem:factorial}
For \(m,j\ge1\) one has \(j! D(m)^j\mid D(jm)\).
\end{lemma}
\begin{proof}
Fix \(p\) and write \(q=q_p(m)\). If \(q>0\), then \(q_p(jm)\ge jq\), and
\[
 \frac{(jq)!}{(q!)^j j!}
\]
counts partitions of \(jq\) distinct objects into \(j\) unlabelled blocks of size \(q\). This proves the required inequality at \(p\). If \(q=0\), use \(a_p(jm)\ge\lfloor j/(p-1)\rfloor\ge v_p(j!)\).
\end{proof}

\subsection{The action}

We recall the characteristic zero results of Drinfeld \cite[Proposition 5.8 and \S5]{Dr}, in the form used in \cite[\S3.1]{APS}. Truncated associators lift without denominator restrictions. The prounipotent graded Grothendieck--Teichm\"uller group \(G=\mathrm{GRT}_1\) acts simply transitively on associators of parameter one by
\[
 T_g F=F(gxg^{-1},y)g .
\]
Here the inverse inside the argument is ordinary series inversion. The same formula on elements of \(G\) gives its group law, with \(T_g T_h=T_{T_g h}\). Write \(\mathfrak g_m\) for the degree \(m\) part of its rational Lie algebra and
\[
 \Lambda_m=\mathfrak g_m\cap\mathbb Z\langle x,y\rangle_m,\qquad
 r_m=\operatorname{rank}\Lambda_m .
\]
The group has zero components in degrees one and two. The Lie equations are homogeneous rational linear equations in each degree. The lattice is saturated, so a basis of \(\Lambda_m\) extends to a basis of the ambient word lattice. In particular its coordinates can be extracted by integral linear forms, and its base change to \(\mathbb Z_p\) is the corresponding local intersection.

Whenever two truncated associators agree below degree \(m\), their difference in degree \(m\) belongs to \(\mathfrak g_m\) over the ground field. Lift both in characteristic zero and take their transporter \(g\). The first nonconstant term of \(g\) acts by addition in its own degree and equals the leading term of its group logarithm. Hence \(g\) is trivial below \(m\), and its degree \(m\) term is the asserted Lie element. The same argument holds for two group elements.

For homogeneous \(\psi\in\mathfrak g_m\) the term of degree \(jm\) in \(\exp_G(\psi)\) is \(1/j!\) times an integral homogeneous polynomial of degree \(j\) in its word coefficients. Indeed the infinitesimal action on series is
\[
 L_\psi F=\delta_\psi F+F\psi,\qquad
 \delta_\psi x=[\psi,x],\quad \delta_\psi y=0,
\]
where \(\delta_\psi\) is a derivation. Exponentiating the action and applying it to \(1\) gives the assertion by iteration, as in \cite[Proposition 4.1]{APS}. It follows that the condition
\begin{equation}\label{eq:fact}
 j!W(m)^j\mid W(jm)\qquad(j\ge1,\ r_m>0)
\end{equation}
makes every homogeneous exponential of a \(W\)-bounded Lie element \(W\)-bounded. The same proof works with polynomial parameters over \(\mathbb Z\).

Both products and ordinary inversion at constant term one preserve the bounds by \eqref{eq:super}. So does \(T_g F\) for bounded \(g,F\), since each output coefficient is an integral polynomial in the input coefficients whose weighted degree is the output word length. Conversely, given two bounded associators and their transporter, the transporter is bounded. In degree \(m\), solve \(T_g F=F'\) for \(g_m\), which occurs with coefficient one. The remaining terms involve only \(F,F'\) and smaller degrees of \(g\). This argument also applies to group division and to a finite truncation.

\subsection{The local input and the prime two}\label{sec:local-input}

We give details of the valuation calculation behind the local existence theorem of \cite[Theorem 3.4]{APS}. The purpose is to track both the conjugation and the dilation in different coordinates. In particular, the dilation produces a lower-degree term at two for which one extra factor of two matters.

For odd \(p\) choose \(\lambda\in\mathbb Z_p^\times\) whose residue generates \(\mathbb F_p^\times\) and with \(v_p(\lambda^{p-1}-1)=1\). At two choose \(\lambda=5\). The input from the cyclotomic character and the fixed point theorem \cite[Theorems 2.1 and 3.1, and \S3.2]{APS} is a pair \((\lambda,f)\) and a parameter-one associator \(F\) over \(\mathbb Q_p\) such that
\[
 f(FxF^{-1},y)\, F=F(\lambda x,\lambda y).
\]
Here \(f\) lies in the pro-\(p\) free group and has zero linear term. In particular in the variables \(X=e^x-1,\ Y=e^y-1\), its expression \(\widehat f\) has integral coefficients and begins with \(1\) in degrees below two. This integrality also follows by multiplying \(1+X,1+Y\) and their inverses and passing to the pro-\(p\) limit in every degree and precision. The group of series with constant term one truncated at a fixed degree over \(\mathbb Z/p^h\mathbb Z\) is a finite \(p\)-group, by its degree filtration.

Write \(F=\widehat F(X,Y)\) and \(U(T)=(1+T)^\lambda-1\). Then
\begin{equation}\label{eq:fixed}
 \widehat f(\widehat F X\widehat F^{-1},Y)\widehat F
   =\widehat F(U(X),U(Y)).
\end{equation}
All coefficients of \(U\) are \(p\)-integral by continuity of the binomial polynomials on the dense nonnegative integers of \(\mathbb Z_p\). We prove the bound \(v_p(\widehat F_m)\ge-a_p(m)\) in the sense of all coefficients. It holds through degree one. In degree \(m\ge2\), after removing \(\widehat F_m\) on the left of \eqref{eq:fixed}, every term contains at least two letters coming from \(\widehat f-1\). The total weight of the remaining coefficients of \(\widehat F\) is at most \(m-2\), including those arising by inversion. By induction their valuation is at least \(-a_p(m-2)\). On the right the leading term is \(\lambda^m\widehat F_m\). Terms from input lengths at most \(m-2\) have the same lower bound, and those from length \(m-1\) have bound
\[
 -a_p(m-1)+v_p\left(\binom{\lambda}{2}\right),
\]
because exactly one letter has been replaced by a quadratic term.

For odd \(p\) the entire error has valuation at least \(-a_p(m-1)\). The divisor \(\lambda^m-1\) has valuation zero unless \(p-1\mid m\), and valuation \(1+v_p(m/(p-1))\) otherwise. This is exactly \(a_p(m)-a_p(m-1)\). At two the divisor has valuation \(2+v_2(m)\) and \(v_2(\binom52)=1\). The two required inequalities are
\[
 a_2(m)-a_2(m-2)\ge 2+v_2(m),\qquad
 a_2(m)-a_2(m-1)+1=2+v_2(m).
\]
Both follow from \(a_2(m)=m+v_2(m!)\). The divisor valuations used here follow by binomial expansion, since raising \(1+p^s u\) with \(u\) a unit to a prime-to-\(p\) power preserves the valuation of its difference from one, and raising it to the \(p\)th power increases it by one when \(s\ge1\) for odd \(p\) or \(s\ge2\) at two.

Finally, returning from \(X,Y\) to \(x,y\) adds denominators \(\prod_{j=1}^r k_j!\) to a coefficient of input length \(r\), with \(k_j\ge1\), \(\sum_j k_j=m\). Since
\[
 \sum_j v_p(k_j!)\le\left\lfloor\frac{m-r}{p-1}\right\rfloor
 \le a_p(m)-a_p(r),
\]
the bound is unchanged. This proves the local estimate from the fixed point input.

\subsection{From local existence to a rational even base point}

For each prime \(p\), Theorem 3.4 of \cite{APS} together with the surjectivity of the cyclotomic character \(\mathrm{GT}_p\to\mathbb Z_p^\times\) used there supplies a \(D\)-bounded parameter-one associator over \(\mathbb Q_p\), as discussed in Section~\ref{sec:local-input}. Given any local \(D\)-bounded truncation, start with that full associator and match successive degrees up to the truncation. At each step the discrepancy \(\psi_m\) belongs to \(D(m)^{-1}(\Lambda_m\otimes\mathbb Z_p)\). Acting by \(\exp_G(\psi_m)\) corrects the degree and preserves the earlier ones. Lemma~\ref{lem:factorial} keeps the whole series within bounds. This proves local lifting without a global logarithm estimate.

Suppose a rational bounded prefix through degree \(m-1\) has been fixed. The equations in the new coefficients are affine linear over \(\mathbb Q\), since in a product a degree \(m\) unknown can only meet constant factors. Substitute \(D(m)^{-1}\) times a vector of unknowns and clear denominators. The resulting integral system has a solution in \(\mathbb Z_p\) for every prime by local lifting. Smith normal form gives an integral solution. Indeed each nonzero diagonal entry must divide its transformed right side at every prime, and every zero row has zero right side. These finite systems are effective, since degreewise the braid relations can be imposed by rational linear algebra. Choosing zero for the free Smith coordinates after a fixed reduction gives a deterministic extension procedure to any finite degree.

If the prefix is even and \(m\) is odd, a lift with zero new term is available. Simultaneously negating \(x,y\) preserves the equations. For the hexagon, invert the identity, use antisymmetry, and exchange the two remaining variables after a cyclic permutation. The given lift and its negated-variable transform therefore have opposite degree \(m\) terms and the same prefix. Their midpoint solves the affine equations and has zero new term, which is integral also at two. Iterating proves even lifting locally and rationally. In particular one can start with the constant prefix. Together with the compulsory divisors this completes the proof of Theorem~\ref{thm:sharp}.

\begin{corollary}\label{cor:radius}
Let \(M_m\) be the maximum \(p\)-adic absolute value of the degree \(m\) coefficients of a local associator. The radius \((\limsup_m M_m^{1/m})^{-1}\) is at most \(p^{-p/(p-1)^2}\), with equality for every \(D\)-bounded associator. At this radius the sequence \(M_m p^{-mp/(p-1)^2}\) does not tend to zero.
\end{corollary}
\begin{proof}
Legendre's formula gives
\[
 a_p(m)=\frac{p q_p(m)-s_p(q_p(m))}{p-1},
\]
where \(s_p\) denotes the sum of base \(p\) digits. Along \(m=(p-1)p^k\), \(k\ge1\), the degrees are even and \(a_p(m)=mp/(p-1)^2-1/(p-1)\). The compulsory divisor argument gives \(M_m\ge p^{a_p(m)}\) there. For a bounded series the opposite inequality holds in all degrees.
\end{proof}

\section{Which denominators permit lifting?}

The next criterion quantifies over all truncations. Requiring a single bounded associator would impose only the first condition.

\begin{theorem}\label{thm:criterion}
Suppose \(W\) satisfies \eqref{eq:super}. There exists a \(W\)-bounded rational associator and every \(W\)-bounded rational truncation extends to one if and only if
\[
 D(2n)\mid W(2n)\quad(n\ge1),\qquad
 j!W(m)^j\mid W(jm)\quad(j\ge1,\ r_m>0).
\]
Under these conditions the analogous local lifting statements hold at every prime, and even prefixes lift evenly.
\end{theorem}
\begin{proof}
The first condition is necessary by Theorem~\ref{thm:sharp}. It supplies a \(W\)-bounded even base point \(F\) by the same theorem. If the second condition holds, the homogeneous corrections in Section~\ref{sec:lifting} match any bounded target prefix starting from \(F\). For an even target all corrections of odd degree are zero, since even homogeneous corrections preserve evenness.

Conversely fix \(m\) with \(r_m>0\) and let \(e\) be a basis element of \(\Lambda_m\). Act on \(F\) by \(\exp_G(e/W(m))\) through degree \(m\) only. The result agrees with \(F\) below degree \(m\) and adds \(e/W(m)\) in that degree. It is a bounded truncation whether or not \eqref{eq:fact} holds. Lift it to a full bounded associator. Its transporter from \(F\) is bounded by the triangular division argument. The degree \(m\) part of the transporter is \(e/W(m)\), so an integral combination of coefficients is \(1/W(m)\) by saturation. The transporter is group-like. The shuffle argument therefore puts \(1/(j!W(m)^j)\) in \(W(jm)^{-1}\mathbb Z\) for all \(j\), as required.
\end{proof}

\begin{corollary}\label{cor:min}
For the order of pointwise divisibility the least sequence in Theorem~\ref{thm:criterion} on \(S=\{0,2,3,\ldots\}\) is
\[
 W_{\min}(m)=
 \begin{cases}
 D(m)&m\text{ even},\\
 D(m-3)&m\ge3\text{ odd}.
 \end{cases}
\]
On all nonnegative degrees the least sequence is \(W(m)=D(2\lfloor m/2\rfloor)\).
\end{corollary}
\begin{proof}
Every such \(W\) must contain \(D(m-3)\) in odd degrees \(m\ge3\) by \eqref{eq:super}. On all degrees the decomposition \(m=1+(m-1)\) forces the stronger divisor \(D(m-1)\) for odd \(m\). For the respective domains put \(b=3\) or \(b=1\), and \(d(m)=m\) for even \(m\), \(d(m)=m-b\) for odd \(m\). In each case \(d(i+j)\ge d(i)+d(j)\), so \(W(m)=D(d(m))\) satisfies \eqref{eq:super}. Also \(d(jm)\ge j d(m)\). For \(d(m)>0\) use Lemma~\ref{lem:factorial} and monotonicity of \(D\) under divisibility. For \(d(m)=0\) and \(r_m>0\) only \(b=m=3\) needs attention. Then \(d(3j)\ge j-1\) and \(j!\mid D(j-1)\) by Legendre's formula.
\end{proof}

\section{Integral models and congruences}\label{sec:models}

Fix \(N\ge2\) and a sequence \(W\) satisfying Theorem~\ref{thm:criterion}. Use coordinates \(W(m)[w]F\) on words of length \(2\le m\le N\), with constant and linear terms fixed. Let \(\mathcal A^W_N\) and \(\mathcal G^W_N\) be the scheme-theoretic closures over \(\mathbb Z\) of the rational truncated associator variety and the rational truncated group in these coordinates. Equivalently their coordinate rings are the \(\mathbb Z\)-subalgebras of the rational coordinate rings generated by the indicated functions. This convention takes all integral consequences of the rational equations before reduction at a prime. It avoids dependence on a choice of equations with cleared denominators.

\begin{theorem}\label{thm:models}
Put \(R_N=\sum_{m\le N}r_m\). Both closures are isomorphic over \(\mathbb Z\) to \(\mathbb A^{R_N}\), compatibly with truncation by coordinate projections. The group law and action extend to the closures and make \(\mathcal A^W_N\) a trivial \(\mathcal G^W_N\)-torsor. The closures of the even loci have the same description with only even indices.
\end{theorem}
\begin{proof}
Choose a basis \(e_{m,i}\) of each \(\Lambda_m\). Starting with \(1\) for the group or a fixed bounded even rational \(F_0\) for the associators, act in increasing order of \(m\) by
\[
 \exp_G\left(\frac{1}{W(m)}\sum_{i=1}^{r_m} U_{m,i}e_{m,i}\right).
\]
For rational coordinates this parametrizes the truncated variety with polynomial inverse, by successive subtraction of lower contributions and extraction of the unique degree \(m\) discrepancy. These constructions give identities of polynomial functions over characteristic zero, since the same argument works over an algebraic closure. For the group one can equivalently use its characteristic zero exponential isomorphism.

The scaled word coefficients are integral polynomials in \(U\) by \eqref{eq:super} and \eqref{eq:fact}. In degree \(m\) they form a vector
\[
 P_m(U_{<m})+\sum_i U_{m,i}e_{m,i}
\]
where \(P_m\) has integral coefficients. The integral coordinate forms of \(\Lambda_m\) recover all \(U_{m,i}\) after subtracting \(P_m\). By induction the coordinate subalgebra is exactly \(\mathbb Z[U_{m,i}:m\le N]\).

The action, multiplication and division have integral polynomial formulas in scaled word coordinates by \eqref{eq:super} and triangular division. All their identities hold integrally because they hold over \(\mathbb Q\) and the polynomial coordinate rings are torsion free. In particular evaluation of the action at \(F_0\) identifies the group with the torsor. Omitting the odd corrections parametrizes the even locus by parity and uniqueness in characteristic zero. The same subalgebra argument gives its closure.
\end{proof}

In particular, for any finite commutative ring \(B\), the number of lifts of a fixed \(B\)-point through degree \(k\) to degree \(N\ge k\ge2\) is \(|B|^{R_N-R_k}\). Every point modulo an integer \(M\ge1\) lifts to an integral point and then to an infinite bounded rational associator. The same statement holds with a prescribed exact bounded rational prefix if the given point reduces to that prefix. Indeed one fixes the earlier integral parameters and lifts the remaining residues independently. For a finite set of primes the Chinese remainder theorem therefore realizes simultaneous congruences to any specified local bounded extensions of a common prefix. The precision applies directly to the scaled word coefficients, without loss in the triangular conversion.

\subsection{Unscaled group coordinates}

The unscaled group closure \(\mathcal H_N\) is defined using \([w]g\) itself. Group multiplication and division still extend because they have integral word formulas. The relation to the smooth model reveals a different arithmetic in small characteristic. For the comparison use \emph{separate} exponentials for the individual basis vectors, ordered first by \(m\), then by \(i\). This gives another integral chart in Theorem~\ref{thm:models} by exactly the same triangular argument. Denote the corresponding unscaled rational parameters by \(X_{m,i}\), so \(U_{m,i}=W(m)X_{m,i}\).

\begin{proposition}\label{prop:unscaled}
Inside \(\mathbb Q[X_{m,i}:m\le N]\) one has
\[
 \mathcal O(\mathcal H_N)=
 \mathbb Z\left[\frac{X_{m,i}^a}{a!}:1\le a\le\lfloor N/m\rfloor,\ 1\le i\le r_m\right].
\]
In particular the union of the coordinate rings under truncation is the free divided power algebra on these variables, with the convention of \cite{DP}.
\end{proposition}
\begin{proof}
Each exponential involves only the indicated divided powers to the requisite degree. The action uses integral multiplication, substitution and inversion. Conversely, assuming the divided powers from lower weights through weighted degree \(m\) already available, subtract the lower contributions in degree \(m\). Saturation recovers \(X_{m,i}\), as in Theorem~\ref{thm:models}. Each recovered \(X_{m,i}\) is an integral polynomial of weight \(m\) in word coefficients, since the starting series is \(1\) and every operation preserves weights. By shuffle it is an integral linear combination of single coefficients of that weight. The divided shuffle powers thus give \(X_{m,i}^a/a!\) as soon as \(am\le N\). Induction on the generator weight, recovering all permitted powers at each step, proves equality.
\end{proof}

\begin{corollary}\label{cor:frob}
For \(W=D\) and \(N\ge p(p-2)\), the scheme-theoretic image of
\((\mathcal H_N)_{\mathbb F_p}\to(\mathcal G^D_N)_{\mathbb F_p}\)
is cut out in the separate exponential chart by
\[
 U_{m,i}=0\quad(m\ge p-1),\qquad U_{m,i}^p=0\quad(m<p-1).
\]
Projection onto degrees below \(p-1\) identifies this image with the first Frobenius kernel of that truncated group. The group through degrees below three is understood to be trivial.
\end{corollary}
\begin{proof}
Scaling the words induces the stated group morphism, with pullback \(U_{m,i}\mapsto D(m)X_{m,i}\). In the high degrees \(p\mid D(m)\). Below \(p-1\) the multipliers are units and \(pm\le N\), so \(X_{m,i}^p=p!(X_{m,i}^p/p!)\) vanishes after reduction. There are no more relations. Indeed the ring of Proposition~\ref{prop:unscaled} is multigraded by the exponents of the \(X\)'s. In every multidegree with individual exponents less than \(p\), its localization at \(p\) is freely spanned by the ordinary monomial, because every factorial that can occur there is a unit. This proves the kernel description. The projected equations are precisely the vanishing of the \(p\)th powers of coordinates centered at the identity, as claimed.
\end{proof}

\section{Arbitrary denominator sequences}\label{sec:any}

We can dispense entirely with \eqref{eq:super} for the lifting question. The cost is that the criterion must test mixed products. We first compute the full coefficient module at any point. This also gives a test for a single prescribed prefix, even when other prefixes fail to lift.

Fix a $D$-bounded even rational associator $\Phi_0$ from Theorem~\ref{thm:sharp}. Use the separate exponentials of Proposition~\ref{prop:unscaled}, taking the product in some fixed order by weight. Denote the parameters of the resulting action on $\Phi_0$ by $X_i$, where $i$ ranges over the pairs $(m,j)$ and $m_i=m$. For $d\ge0$ write
\[
 \mathcal P_d=\{(n,\alpha):2n+\textstyle\sum_i m_i\alpha_i=d\},
\]
using nonnegative integers and finite support. For a point $\Phi$ over $\mathbb Q$ let $M_d(\Phi)$ be the $\mathbb Z$-module spanned by its degree $d$ word coefficients. Over $\mathbb Q_p$ use the $\mathbb Z_p$-span.

\begin{theorem}\label{thm:profile}
For the indicated coordinates of any parameter-one associator one has
\[
 M_d(\Phi)=\sum_{(n,\alpha)\in\mathcal P_d}
 \frac{1}{D(2n)}\prod_i\frac{X_i^{\alpha_i}}{\alpha_i!}\,R ,
 \qquad R=\mathbb Z\ \text{or}\ \mathbb Z_p .
\]
The equality holds also through any given truncation. Consequently, a bounded prefix for an arbitrary positive integer sequence $W$, with $W(0)=1$, extends within the bounds if and only if all terms on the right involving only the prescribed coordinates belong to $W(d)^{-1}R$ in every degree $d$. When this holds, every later coordinate may be set to zero.
\end{theorem}
\begin{proof}
Perform the calculation first with the $X_i$ indeterminate. The module spanned by the word functions in degree $d$ contains all products of functions in smaller degrees of total degree $d$, by shuffle. It contains the constant $1/D(2n)$ in degree $2n$. Indeed, the combinations in the compulsory divisor argument are constants by Lemma~\ref{lem:depth}. Each has valuation at least $-a_p(2n)$ at every prime, by evaluation at $\Phi_0$, and for each prime dividing $D(2n)$ one of them attains equality there. To exclude extra common numerator factors, include the constant $24^{-n}$ from the $n$th power of the degree two coefficient. B\'ezout gives the assertion.

The inclusion into the proposed module follows by expanding the ordered exponentials and the action. Every term is linear in one coefficient of $\Phi_0$, of some even degree $2n$. For fixed exponent $\alpha_i$, distributing the occurrences among pieces of the substitution and ordinary inversion costs a denominator dividing $\alpha_i!$ by the multinomial formula. The remaining factors are integral word coefficients of the exponential recursion. This proves the inclusion in every degree independently of the reverse inclusion.

To recover a coordinate of weight $m$, subtract the degree $m$ terms formed with smaller weights alone. They already belong to the coefficient module by the expansion, the constant calculation and induction on $m$. The remaining linear combination of basis vectors yields each $X_i$ by saturated coordinate extraction. Its divided powers are then supplied by shuffle in the corresponding multiples of degree $m$. Products give every indicated term. Evaluating these module equalities proves the formula, including for prefixes by the triangular parametrization. Terms with no later coordinate are forced in any extension, and setting the later coordinates to zero leaves just those terms.
\end{proof}

\begin{corollary}\label{cor:any}
For an arbitrary $W$ as above, existence and lifting of every bounded rational truncation are equivalent to the following divisibilities for all $d$ and all $(n,\alpha)\in\mathcal P_d$, as expressed by
\[
 D(2n)\prod_i \alpha_i!\,W(m_i)^{\alpha_i}\ \mid\ W(d).
\]
Equivalently it suffices to use one variable in each weight with $r_m>0$. Under these conditions the bounded points are exactly the independent choices $X_i\in W(m_i)^{-1}R$, both rationally and locally. The least sequence for the lifting problem without any multiplication assumption is $D(d)$ in even degrees, $D(d-3)$ in odd degrees at least three, and $1$ in degree one.
\end{corollary}
\begin{proof}
The formula shows sufficiency, and the single-coordinate terms show the indicated individual bounds are necessary for any point. Conversely suppose every bounded prefix extends. Starting with the constant prefix, construct successively a bounded prefix with all $X_i=1/W(m_i)$ through that degree. At degree $m$ first take an extension, so all terms involving only earlier coordinates are allowed. The only new terms in the formula in degree $m$ are the individual coordinates of that weight. Replacing them by the specified values therefore preserves boundedness through $m$. This induction proves necessity by applying the formula to the resulting series. Concentrating each weight in one variable gives the strongest divisibility by the multinomial formula.

For minimality the pure constants force the stated even sequence. There is a nonzero element in degree three, namely $[x+y,[x,y]]$, as follows by substitution in the linearized equations. Taking one degree-three coordinate and the remaining degree even forces $D(d-3)$ in odd degree. Corollary~\ref{cor:min} supplies sufficiency, and the linear term always vanishes.
\end{proof}

For instance, increasing $W(2)$ alone above its least value never changes the answer, since the quadratic coefficient is fixed. Such a change can destroy \eqref{eq:super}. The all-degree condition for an individual prefix in Theorem~\ref{thm:profile} is an equivalence, without an assertion of finite decidability for an arbitrary input sequence.

\subsection{The least enlargement of a prescribed sequence}\label{sec:enlarge}

The divisibilities give a direct way of repairing a sequence when all of its original allowances must be preserved. Iterating the mixed-product test one failure at a time could create new failures at larger weights. A single least common multiple in each degree suffices.

For positive integers \(B(d)\), \(B(0)=1\), define
\begin{equation}\label{eq:close}
 B^*(d)=\operatorname{lcm}\left(
 B(d),\
 D(2n)\prod_i \alpha_i! B(m_i)^{\alpha_i}
 \ \bigg|\ (n,\alpha)\in\mathcal P_d\right),
\end{equation}
where \(B(d)\) is always included, even for an empty indexing set. We order sequences by divisibility.

\begin{theorem}\label{thm:close}
The least sequence above \(B\) for which all bounded associator prefixes lift is \(B^*\). In particular the operator \(B\mapsto B^*\) is increasing and idempotent. Its fixed sequences are closed under pointwise greatest common divisors.
\end{theorem}
\begin{proof}
Every liftable enlargement contains each entry in \eqref{eq:close} by Corollary~\ref{cor:any}. For the converse work at one prime \(p\) at a time. Fix \(d\) and a mixed-product test in degree \(d\), with factors indexed by \(i\) of multiplicity \(\alpha_i>0\). For each such \(i\) choose a term of \eqref{eq:close} achieving the maximum valuation for \(B^*(m_i)\). We can use a term indexed by \(\mathcal P_{m_i}\), since even \(B(m_i)\) occurs in this way through the singleton coordinate. Write its data as \((n_i,\beta_i)\). Thus
\[
 m_i=2n_i+\sum_h m_h\beta_{ih}.
\]
The flattened indices
\[
 n'=n+\sum_i\alpha_i n_i,\qquad
 \gamma_h=\sum_i\alpha_i\beta_{ih}
\]
belong to \(\mathcal P_d\). We check that
\begin{align*}
 &D(2n)\prod_i\alpha_i!
 \left(D(2n_i)\prod_h\beta_{ih}!\right)^{\alpha_i}\\
 &\hspace{6em}\mid D(2n')\prod_h\gamma_h! .
\end{align*}
For \(n_i>0\), assign \(\alpha_i!\) to the \(D\)-factor and use Lemma~\ref{lem:factorial} and \eqref{eq:super}. For \(n_i=0\), choose \(h(i)\) with \(\beta_{i,h(i)}>0\) and assign \(\alpha_i!\) there. For each \(h\), distribute a set of \(\gamma_h\) elements into labelled batches of sizes \(\alpha_i\beta_{ih}\). Break each batch into \(\alpha_i\) ordered blocks of size \(\beta_{ih}\), forgetting the order only for those \(i\) that assigned their factorial to \(h\). This counts an integer because those blocks are nonempty. The resulting divisibility pays all remaining factorials. The powers of \(B(m_h)\) agree exactly. Thus the flattened term pays the test at \(p\), and the same holds at every prime.

Monotonicity follows from the formula. Applying minimality to \(B^*\) gives idempotence. For a pointwise greatest common divisor its enlargement is bounded above by every sequence in the family, proving the last assertion.
\end{proof}

\begin{example}
Let \(B\) be the least sequence from Corollary~\ref{cor:any} with just \(B(3)\) changed from \(1\) to \(b\). For \(d\ne 1\) the answer can be written
\[
 B^*(d)=
 \operatorname{lcm}_{\,0\le j\le d/3,\ d-3j\ne1}
 \left(j!\,b^j W_{\min}(d-3j)\right).
\]
Here the notation \(W_{\min}\) uses the support monoid. For the upper bound group all degree-three occurrences and apply the original lifting criterion to everything else. For the reverse bound, an even remainder uses a pure constant. An odd remainder at least three uses that constant and one extra degree-three variable, paid by the term with \(j+1\) occurrences. For instance \(B^*(6)=\operatorname{lcm}(D(6),2b^2)\). This calculation illustrates the interaction between one extra allowance and the fixed even denominators.
\end{example}

\subsection{When the regularity of the scaled model is forced}

The use of \eqref{eq:super} in the scaled coordinate model can also be removed. For any sequence \(W\) retain the definition of the two closures by their coordinate subalgebras. Write \(\mathcal G^W_N\) for the group \emph{variety} so obtained, deferring the integral group structure until it has been justified.

\begin{proposition}\label{prop:arbitrary-model}
If the mixed tests of Corollary~\ref{cor:any} hold, the conclusion of Theorem~\ref{thm:models} holds without \eqref{eq:super}. Conversely, suppose \(\mathcal A^W_N\) has an integral point for every \(N\), and every truncation map of these closures is surjective on integral points. Then the mixed tests hold.
\end{proposition}
\begin{proof}
In Theorem~\ref{thm:profile} substitute \(X_i=U_i/W(m_i)\) before evaluation. The tests put the scaled coefficients in \(\mathbb Z[U]\), and integral triangular extraction of \(U_i\) works exactly as before. For the group the same argument uses the terms \(n=0\). To compose two group elements, concatenate their lists of separate exponentials. For the action concatenate the list acting on the base associator and the list acting afterwards. Coordinates of the same weight now occur with two independent sets of exponents. A factorial of a sum is divisible by the product of the factorials, so the same tests suffice. Reversing the lists and negating the parameters gives integral inversion in the group. The orbit map of the base point in the two charts is the identity, so the torsor is trivial. The parity argument is unchanged.

For the converse an integral point of the closure is exactly a bounded rational truncation in scaled coordinates. Indeed it gives such a truncation after tensoring with \(\mathbb Q\). Conversely its integral coordinate values kill every polynomial in the ideal of the closure since they kill it rationally. The assumed lifting therefore constructs a bounded extension of each prefix. Apply Corollary~\ref{cor:any}.
\end{proof}

This conclusion concerns integral polynomial identities before reduction. For a poorly chosen cleared system, reduction can produce spurious solutions. Even the fixed coefficient \(24[xy]\Phi=1\) illustrates the problem. In the scaled variable \(u=24[xy]\Phi\) the equation is \(u=1\), whereas \(24(u-1)=0\) has the same rational solutions and imposes no restriction in characteristic two or three.

\section{Local coefficients, slopes and radii}\label{sec:slopes}

Let \(K/\mathbb Q_p\) be a finite extension, with ring of integers \(\mathcal O\), uniformizer \(\pi\) and ramification index \(e\). Use the valuation \(v\) with \(v(p)=1\), so the integral valuation is \(w=e v\) and \(w(\pi)=1\). Fix \(\lambda\in K^\times\) as associator parameter. Thus \(x/2,y/2,z/2\) in the exponents of the hexagon are replaced by \(\lambda x/2,\lambda y/2,\lambda z/2\). Act on
\(\Phi_0(\lambda x,\lambda y)\) in separate exponential coordinates \(X_i\), with the parameters measured \emph{after} scaling. This parametrizes all such associators, by conjugating the parameter-one action by the dilation of letters. The analogous construction with base point \(1\) parametrizes the group, and will be denoted by \(\lambda=0\) when using the coefficient formulas.

\begin{theorem}\label{thm:ramified}
Write \(b_i=-v(X_i)\) and \(c=-v(\lambda)\), taking the value \(-\infty\) for a zero parameter. Put
\[
 h_d=\log_p\max_{|u|=d}|[u]\Phi|_p .
\]
With \(0\cdot(-\infty)=0\) and an empty maximum equal to \(-\infty\), one has
\begin{equation}\label{eq:max}
 h_d=\max_{\mathcal P_d}
 \left(2nc+a_p(2n)+\sum_i\bigl(\alpha_i b_i+v_p(\alpha_i!)\bigr)\right).
\end{equation}
For integers \(A_d\) with \(A_0=0\), require \([u]\Phi\in\pi^{-A_d}\mathcal O\) in degree \(d\). Existence and lifting of all bounded prefixes are equivalent to
\begin{equation}\label{eq:ramified}
 2ne c+e a_p(2n)+\sum_i\bigl(\alpha_i A_{m_i}+e v_p(\alpha_i!)\bigr)
 \ \le\ A_d
 \quad((n,\alpha)\in\mathcal P_d).
\end{equation}
Negative \(A_d\) are allowed. For the group all terms with \(n>0\) are omitted.
\end{theorem}
\begin{proof}
Before scaling, the polynomial coefficient module of Theorem~\ref{thm:profile} remains an equality after extension of scalars to \(\mathcal O\), using its two explicit inclusions. Dilation multiplies a degree \(d\) word by \(\lambda^d\) and each weight \(m_i\) group parameter by \(\lambda^{m_i}\). The surviving factor of \(\lambda\) on an indexed term is exactly \(\lambda^{2n}\). This substitution of parameters is legitimate even when \(\lambda\) is not a unit, since the polynomial identities have constant integral coefficients and we evaluate in \(K\). For the group use Proposition~\ref{prop:unscaled} with the same weightwise shuffle argument. The fractional ideal generated by a finite family in \(K\) has valuation equal to its minimum valuation. This gives \eqref{eq:max}, so cancellations among contributions to a particular word do not affect the answer.

The sufficiency of \eqref{eq:ramified} follows by choosing \(X_i\) independently in \(\pi^{-A_{m_i}}\mathcal O\). The singleton terms in \eqref{eq:max} force membership in those ideals. Conversely set each \(X_i=\pi^{-A_{m_i}}\), one weight at a time. The lifting assumption supplies all lower contributions in the next weight, and the singleton terms allow this replacement. The same induction as in Corollary~\ref{cor:any} forces \eqref{eq:ramified}.
\end{proof}

\subsection{All possible radii}

Set
\[
 \eta=\frac1{p-1},\qquad \sigma=\frac{p}{(p-1)^2},\qquad
 \rho_0=c+\sigma,\qquad \rho_i=\frac{b_i+\eta}{m_i}.
\]
Use \(\rho_0=-\infty\) for the group. Distinguish the radius of the coefficient series from convergence after a particular substitution into a matrix algebra. Passing to a quotient can kill coefficients on which the radius estimate relies.

\begin{theorem}\label{thm:radius-exact}
For the series in Theorem~\ref{thm:ramified} the coefficient radius is
\[
 p^{-\rho},\qquad \rho=\sup\bigl(\{\rho_0\}\cup\{\rho_i\}_i\bigr).
\]
The conventions \(p^{-\infty}=0\) and \(p^{-(-\infty)}=+\infty\) apply. If \(\rho\) is real, the boundary condition \(h_d-\rho d\to-\infty\) holds precisely when
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item every displayed slope, including \(\rho_0\), is strictly smaller than \(\rho\), and
 \item \(m_i\rho-b_i\to+\infty\) as \(m_i\to\infty\).
\end{enumerate}
\end{theorem}
\begin{proof}
For \(t\ge0\) put \(r=t-(p-1)q_p(t)\). Legendre's formula gives the identities
\begin{align}
 \sigma t-a_p(t)&=\sigma r+\eta s_p(q_p(t)),\label{eq:basecost}\\
 j m_i\rho-(j b_i+v_p(j!))
   &=j m_i(\rho-\rho_i)+\eta s_p(j).\label{eq:varcost}
\end{align}
The second identity is used only for finite \(\rho\) and nonzero \(X_i\). For a finite upper bound on all slopes, these formulas with that upper bound in place of \(\rho\) show \(h_d\le d\rho\). Conversely, use just one nonzero \(X_i\) with multiplicity \(p^k\) and let \(k\to\infty\). Equation~\eqref{eq:max} gives \(\limsup h_d/d\ge\rho_i\). The pure constant in degree \((p-1)p^k\) for \(k\ge1\) gives the bound \(\rho_0\) when \(\lambda\ne0\). This proves the radius assertion also for unbounded slopes. If all slopes equal \(-\infty\) the series is \(1\).

When a slope attains \(\rho\), the same sequences have bounded deficit \(\rho d-h_d\). The singleton terms force condition (ii). Conversely, suppose (i) and (ii) hold. In a term of \eqref{eq:max} with deficit at most \(C\), every nonzero contribution to the deficit is nonnegative. By (ii), \(m_i(\rho-\rho_i)=m_i\rho-b_i-\eta\) eventually exceeds \(C\). Only finitely many indices can therefore occur. Condition (i) and \eqref{eq:varcost} bound their multiplicities. The strict inequality at \(\rho_0\) bounds the constant degree as well. Thus only bounded total degrees can have deficit at most \(C\), proving the assertion.
\end{proof}

\begin{corollary}\label{cor:natural}
For parameter one the largest possible radius is \(p^{-\sigma}\). A local associator has this radius if and only if
\[
 -v(X_i)\le \sigma m_i-\eta\quad\text{for all } i.
\]
Equivalently every word coefficient of degree \(d>0\) has valuation at least \(-\sigma d+\eta\). For rational associators the natural class of \cite[\S4.2]{APS} is exactly the class maximizing the coefficient radius at every prime.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:radius-exact}, maximality is the given condition on the parameters. In positive degree each nonzero term in \eqref{eq:max} then has deficit at least \(\eta\). For the pure constant use \eqref{eq:basecost}, where either \(r\ge1\) or \(s_p(q_p(t))\ge1\) for \(t>0\). For a variable use \eqref{eq:varcost}. This gives the valuation assertion, which conversely implies the radius bound by taking a limsup. For rational coefficients round the bound to the integer exponents \(b_p(d)\) of the introduction.
\end{proof}

The distinction between the two denominator bounds is visible in degree three at two. One has \(a_2(3)=4\) and \(b_2(3)=5\). Acting on \(\Phi_0\) by the exponential of \(2^{-5}\) times a primitive element of \(\Lambda_3\) gives an associator maximizing every local radius. It violates the sharper degree-three bound. Thus maximal radius cannot replace the factorial estimate in the lifting problem.

\begin{corollary}\label{cor:lambda}
An integral parameter-\(\lambda\) associator over \(\mathcal O\), for \(\lambda\ne0\), exists exactly when \(v(\lambda)\ge \sigma\). In this case an associator is integral exactly when \(v(X_i)\ge\eta\) for every \(i\). Integral elements of the group are specified by the same parameter inequalities without a condition on \(\lambda\).
\end{corollary}
\begin{proof}
Integrality forces all slopes to be nonpositive, and nonpositive slopes imply \(h_d\le0\) in each degree by \eqref{eq:max} and Legendre's formula. For existence set the variable parameters to zero.
\end{proof}

\subsection{Realization at all primes by one rational series}

There are enough distinct weights to prescribe infinitely many local radii independently. We recall the elementary part of the depth argument to specify exactly what input on the ranks we use. For more on the relationship between associators, depth and motivic Lie generators see \cite{Dr,Fur,Brown}. The following calculation does not require an identification of the full Lie algebra with a free Lie algebra.

\begin{lemma}\label{lem:support}
There are nonzero Lie components in every odd degree \(m\ge3\) and every even degree \(m\ge8\).
\end{lemma}
\begin{proof}
The Knizhnik--Zamolodchikov associator at parameter \(2\pi\sqrt{-1}\) has coefficient \(-\zeta(m)\) at \(x^{m-1}y\) in our conventions \cite[Example 5 and Remark 6]{Fur}. Transport the even base point at the same parameter to this associator over \(\mathbb C\). Every nonconstant term of the group element or either associator contains at least one \(y\), because the series is group-like with zero linear term. Consequently the part containing exactly one \(y\) is additive under the action. Replacing \(x\) by \(gxg^{-1}\) in a nonconstant term makes no change at this depth. Taking the group logarithm also preserves this part, by additivity on the one-parameter subgroup. Thus the depth-one projection of \(\mathfrak g_m\) is nonzero for odd \(m\ge3\). The equations are rational and the depth-one Lie component is spanned by \((\operatorname{ad}x)^{m-1}y\), so we can choose a rational Lie element with precisely that leading part.

To see the even degrees, take two such elements with depth-one parts \(A=(\operatorname{ad}x)^a y\) and \(B=(\operatorname{ad}x)^b y\) for \(a=2\) and even \(b>2\). In their bracket only these parts contribute to depth two. Write \(D_Ax=0,\ D_Ay=[A,y]\) for a derivation, so that \(\delta_A=\operatorname{ad}A-D_A\) in the notation of Section~\ref{sec:lifting}. Evaluating \([L_A,L_B]\) at \(1\) gives the depth-two expression
\[
 [A,B]-D_A B+D_B A .
\]
Encode \(x^i y x^j y x^k\) by \(t_0^i t_1^j t_2^k\), and put \(u=t_0-t_1,\ v=t_1-t_2\). The polynomial becomes
\[
 u^a v^b-u^b v^a-(u+v)^b(u^a-v^a)+(u+v)^a(u^b-v^b).
\]
Indeed the product concatenates the two depth-one polynomials and the exterior adjoint action of \(x\) multiplies by \(u+v\). The coefficient of \(u^{a+b-1}v\) is \(a-b\ne0\). The weights \(a+b+2\) run through the claimed even degrees.
\end{proof}

\begin{theorem}\label{thm:prescribe}
For each prime \(p\) choose independently a number
\(\beta_p\in[p/(p-1)^2,+\infty]\). There exists a single rational parameter-one associator of coefficient radius \(p^{-\beta_p}\) at every \(p\). At every prime with \(p/(p-1)^2<\beta_p<\infty\) one may also prescribe independently whether
\(\max_{|u|=d}|[u]\Phi|_p\,p^{-\beta_p d}\to0\).
\end{theorem}
\begin{proof}
Partition the odd weights at least three into disjoint infinite sequences indexed by the primes. Choose one coordinate in each such weight by Lemma~\ref{lem:support}. All coordinates except the ones now specified are zero. At a prime with the minimum allowed \(\beta_p\) leave its entire sequence zero. For \(\beta_p=+\infty\) put \(X=p^{-m^2}\) in the chosen coordinates of the corresponding sequence. For the intermediate case put \(X=p^{-b(m)}\), where
\[
 b(m)=
 \begin{cases}
 \lfloor\beta_p m-\eta-\sqrt m\rfloor &\text{for decay},\\
 \lfloor\beta_p m-\eta-1\rfloor&\text{for failure of decay}.
 \end{cases}
\]
Here \(\eta=1/(p-1)\). All these coordinates are rational. At any other prime they are units, giving slope at most \(\eta'/3<\sigma'\) in the notation for that prime. For the assigned prime the intermediate slopes approach \(\beta_p\) strictly from below, and the gaps in Theorem~\ref{thm:radius-exact}(ii) have the prescribed behavior. The base term deals with every untouched prime. The assertion follows.
\end{proof}

This result allows arbitrary real choices for the radii through a countable family of rational coefficients. It concerns only nonarchimedean growth. No simultaneous bound on real absolute values, as discussed in \cite[Remark 4.4]{APS}, is implicit.

\section{A finite test for a prefix under periodic linear bounds}\label{sec:finite}

The extension criterion of Theorem~\ref{thm:profile} involves infinitely many powers of even one prescribed coordinate. For a class of local bounds it reduces to a finite test. The reduction depends on the exact digit term in Legendre's formula, including the exceptional low digit of \(a_p\).

Work over \(K\) as in Theorem~\ref{thm:ramified}, with \(\lambda\ne0\). Fix a finite prefix and keep only its nonzero coordinates, indexed by a finite set \(J\). Require \(h_d\le H(d)\), where \(H\) takes rational values and, for \(d\ge d_0\), has the form
\begin{equation}\label{eq:period}
 H(d)=\beta d+\kappa_{d\bmod P}
\end{equation}
with \(P\ge1\), \(\beta\in\mathbb Q\) and rational \(\kappa_j\). This includes floors or ceilings of a rational linear function with a periodic correction. Assume \(d_0\ge1\), moving finitely many terms into the initial range if necessary.

Put \(M=2P\), write \(M=p^u M'\) with \(p\nmid M'\), and take \(f\) to be the multiplicative order of \(p\) modulo \(M'\), or \(1\) if \(M'=1\). Choose \(T\ge u\) with \(p^T\ge d_0\), and set
\[
 B=p^{T+f},\qquad
 N_*=p-2+(B-1)\left(p-1+\sum_{i\in J} m_i\right).
\]

\begin{theorem}\label{thm:finite}
The prefix has an extension with \(h_d\le H(d)\) for all \(d\) if and only if both of the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \(\rho_0\le\beta\) and \(\rho_i\le\beta\) for every \(i\in J\).
\item After setting all subsequent coordinates to zero, the bounds hold through degree \(\max(d_0,N_*)\).
\end{enumerate}
The finite check uses only integers, the valuations of the prescribed data and the rational bound parameters.
\end{theorem}
\begin{proof}
Necessity follows from \eqref{eq:max} and the powers used in Theorem~\ref{thm:radius-exact}. For sufficiency, setting the free coordinates to zero minimizes \(h_d\) simultaneously in all degrees. Suppose a failure remains in a degree \(d\ge d_0\), and choose a violating tuple \((n,\alpha)\) supported on \(J\). Write \(2n=(p-1)q+r\) with \(0\le r<p-1\). The cost of this tuple, meaning \(\beta d\) minus its contribution to the maximum, is
\begin{align*}
 &((p-1)q+r)(\beta-\rho_0)+\sigma r+\eta s_p(q)\\
 &\qquad+\sum_{i\in J}
 \left(m_i\alpha_i(\beta-\rho_i)+\eta s_p(\alpha_i)\right).
\end{align*}
It is strictly less than \(-\kappa_{d\bmod P}\). All linear coefficients in \(q,\alpha_i\) are nonnegative.

If any one of these integers \(z\) is at least \(B\), take a nonzero base \(p\) digit in position \(k\ge T+f\). Replace \(z\) by \(z-p^k+p^{k-f}\). This keeps the residue modulo \(M\), since \(k-f\ge u\) and \(p^f\equiv1\pmod{M'}\). In particular the new constant degree is even, and the total degree stays in the same residue class modulo \(P\). It is at least \(p^{k-f}\ge d_0\). The digit sum cannot increase, since we remove one digit unit and add a single power of \(p\). Thus the new tuple still violates the bound. Repetition strictly decreases the sum of these integers, leaving a violation with every \(z<B\), hence \(d\le N_*\), a contradiction.
\end{proof}

\begin{example}
At \(p=2\), take \(H(0)=0\), \(H(d)=2d-1\) for \(d\ge1\), and a prefix whose only nonzero parameter has weight three. Here \(P=1\), \(u=1\), \(f=1\), \(T=1\), \(B=4\) and \(N_*=12\). In fact Corollary~\ref{cor:natural} reduces the test to \(b_i\le5\). The advantage of Theorem~\ref{thm:finite} is that the same finite search applies if some residue classes have stricter bounds, for which the slopes alone cannot suffice. For example, retaining that slope while replacing the bound by \(2d-3\) in degrees \(d\equiv3\pmod6\) excludes \(b_i=5\) in degree three, yet every pure even term still obeys the bounds.
\end{example}

\section{The unscaled model over local rings}\label{sec:unscaled-local}

Theorem~\ref{thm:models} makes lifting over a finite ring immediate for the scaled model. For the unscaled group \(\mathcal H_N\) there are three different questions. One can ask for all points over a finite quotient, for the reductions of integral points at the same truncation, or for the reductions of integral points that extend to every degree. We determine all three sets. The difference already appears for the first coordinate in degree three.

\subsection{Equations in one variable}

Work over \(\mathbb Z_{(p)}\) and use the separate exponential chart of Proposition~\ref{prop:unscaled}. For a variable \(X=X_i\) of weight \(m=m_i\le N\), define
\[
 L=\lfloor\log_p(N/m)\rfloor,\qquad
 d_j=\frac{p^j-1}{p-1},\qquad y_j=\frac{X^{p^j}}{p^{d_j}}
 \quad(0\le j\le L).
\]
Thus \(y_0=X\). The local coordinate algebra is a tensor product over the individual variables, each factor described as follows.

\begin{proposition}\label{prop:chain}
The factor for \(X\) has presentation
\[
 \mathbb Z_{(p)}[y_0,\ldots,y_L]/
 \bigl(y_j^p-p y_{j+1}:0\le j<L\bigr).
\]
It is free over \(\mathbb Z_{(p)}[y_L]\) on the monomials
\(\prod_{j<L} y_j^{a_j}\), \(0\le a_j<p\). In particular the special fibre is the product of an affine line and \(L\) copies of \(\operatorname{Spec}\mathbb F_p[t]/(t^p)\) as a scheme.
\end{proposition}
\begin{proof}
For \(a\le N/m\) write \(a=\sum_{j=0}^L a_jp^j\) with \(0\le a_j<p\). Legendre's formula gives \(v_p(a!)=\sum_j a_j d_j\), so \(X^a/a!\) is a unit times \(\prod_j y_j^{a_j}\). Conversely each \(y_j\) occurs up to a unit among the allowed generators. The equations follow from \(d_{j+1}=p d_j+1\). They reduce all powers below the top to exponents less than \(p\). The reduced monomials times arbitrary top powers have distinct \(X\)-degrees, so they are linearly independent. The same argument in separate variables gives the tensor product decomposition.
\end{proof}

The top generator is essential. Killing its \(p\)th power after reduction, as one would for an infinite divided power algebra, gives an incorrect finite model. For example, at \(N=3p\) the degree-three variable has two generators satisfying \(y_0^p=p y_1\). Modulo \(p\) the value of \(y_1\) may be any element of a field, whereas \(y_0\) must vanish. At \(N=3p^2\), \(y_1\) must vanish as well for field-valued points.

\subsection{Counting all points and the images of truncation}

Keep the notation \(K,\mathcal O,\pi,e,w\) of Section~\ref{sec:slopes}. Write \(Q=|\mathcal O/\pi|\), let \(h\ge1\), \(B_h=\mathcal O/\pi^h\), and take the valuation of zero in \(B_h\) to be \(h\). Put
\[
 \tau=\frac{e}{p-1},\quad
 c_j=\left\lceil\tau(1-p^{-j})\right\rceil,\quad
 c_j(h)=\min\{c_j,\lceil h/p\rceil\},\quad
 c_\infty=\lceil\tau\rceil .
\]
In particular \(c_0=c_0(h)=0\). Define numbers
\[
 t_j(h)=h-\max\{h-e,c_j(h)\},\qquad
 E_j(h)=\sum_{a=0}^{j-1}t_a(h).
\]

\begin{theorem}\label{thm:finite-points}
For a chain of length \(L\) in Proposition~\ref{prop:chain}, the possible \(y_0\)'s over \(B_h\) are precisely \(\pi^{c_L(h)}B_h\). Each has \(Q^{E_L(h)}\) completions. Thus
\[
 \#\mathcal H_N(B_h)
 =\prod_{i:m_i\le N} Q^{h-c_{L_i}(h)+E_{L_i}(h)},
 \qquad L_i=\lfloor\log_p(N/m_i)\rfloor .
\]
For a chain extended from \(L\) to \(L+s\), the image in length \(L\) consists exactly of those points with \(y_L\in\pi^{c_s(h)}B_h\). Its cardinality is
\[
 Q^{h-c_{L+s}(h)+E_{L+s}(h)-E_s(h)} .
\]
Products of these formulas give the images of all truncation maps. The image from the infinite tower is obtained by taking the eventual value as \(s\to\infty\).
\end{theorem}
\begin{proof}
Let a successor \(z\) be required to lie in \(\pi^b B_h\). Then \(x^p=pz\) is solvable precisely when
\(p\,w(x)\ge\min(e+b,h)\).
For any such \(x\), the successors form a coset of the kernel of multiplication by \(p\) on \(\pi^b B_h\), of size \(Q^{h-\max(h-e,b)}\). Starting with \(b=0\) gives the recursion
\[
 c_{j+1}(h)=\min\left(\left\lceil\frac{e+c_j(h)}{p}\right\rceil,
                              \left\lceil\frac hp\right\rceil\right).
\]
Without the cap its solution is \(c_j\), by the identity
\(\lceil (e+\lceil u\rceil)/p\rceil=\lceil(e+u)/p\rceil\).
With the cap the solution is the stated minimum, since once an increasing iteration reaches the cap it stays there. At each step the number of successors is independent of the allowed starting value. Multiplying these sizes proves the first count.

For the image statement, the omitted tail starts at \(y_L\), and the first assertion applied to this tail gives both its admissibility condition and the constant number \(Q^{E_s(h)}\) of completions. Divide the total count by that number. New variables outside the truncation range impose no constraints, as their entire chains may be zero. For the infinite tower the thresholds eventually stabilize. Every admissible endpoint at the stable threshold has a successor at that threshold by the recursion, so one can continue indefinitely.
\end{proof}

In particular, if \(h\le e\), the equations reduce to \(y_j^p=0\) below the top. The count for a single chain is then
\(Q^{h+L(h-\lceil h/p\rceil)}\).
For \(h=1\) it is \(Q\) independently of \(L\), but as soon as the chain grows by one step the only field-valued point in its image is the zero tuple. Thus equality of the numbers of points at two levels need not imply surjectivity even in one variable.

\subsection{Integral lifts and the effect of ramification}

Over \(\mathcal O\) the chain is determined by \(X\), and all its entries are integral exactly when \(w(X)\ge c_L\). Indeed the inequalities \(p^j w(X)\ge e d_j\) increase in strength with \(j\). In contrast to the finite quotients, the nonzero terms \(p y_{j+1}\) therefore allow no choice of a successor. The next calculation identifies the precision lost when passing from the free parameter to the unscaled word coefficients.

\begin{lemma}\label{lem:distance}
For \(X,X'\in\pi^{c_L}\mathcal O\), set \(\delta=w(X-X')\), with \(w(0)=+\infty\) over \(\mathcal O\). Then
\[
 \min_{0\le j\le L} w\bigl(y_j(X)-y_j(X')\bigr)
 =\min\{\delta,\,p^L\delta-e d_L\}.
\]
\end{lemma}
\begin{proof}
For integral entries \(x,x'\) of two chains write \(z=x-x'\) and \(s=w(z)\). In the difference
\[
 \frac{x^p-(x')^p}{p}
 =\frac{z^p}{p}+\sum_{a=1}^{p-1}
 \frac{\binom pa}{p}(x')^{p-a}z^a
\]
all terms in the sum have valuation at least \(s\). If \(s<\tau\) the first term has strictly smaller valuation \(ps-e\). Thus that value is exact and is again less than \(\tau\). If \(s\ge\tau\) the valuation cannot decrease. Iterating these alternatives proves the formula.
\end{proof}

\begin{theorem}\label{thm:images}
Write \(u_L(h)=\max\{h,\lceil(h+e d_L)/p^L\rceil\}\). For each weight variable with chain length \(L\), the numbers of distinct reductions through precision \(\pi^h\) are
\[
 \begin{array}{ll}
 Q^{u_L(h)-c_L}&\text{from integral points through that truncation},\\
 Q^{\max(h-c_\infty,0)}&\text{from integral points in all degrees}.
 \end{array}
\]
For the whole group multiply the answers over the variables through degree \(N\). Reductions can equivalently be taken in all unscaled word coordinates. At \(h=1\), the first image for a single chain is the full affine line on the last coordinate if \(p^L\mid e\), and otherwise the zero point. The second image is always the zero point.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:distance} the reductions agree if and only if \(X-X'\in\pi^{u_L(h)}\mathcal O\). Count the cosets inside \(\pi^{c_L}\mathcal O\). For infinite lifts one must have \(w(X)\ge\sup_j c_j=c_\infty\), so the minimum in the lemma is just \(\delta\). Equality of reductions in the two systems of coordinates is equivalent because the algebra generators in either system are integral polynomials in the other over \(\mathbb Z_{(p)}\).

For the residue field, \(y_L\) can be nonzero only if \(p^L w(X)=e d_L\). Since \(d_L\) is prime to \(p\) for \(L>0\), the condition is \(p^L\mid e\). In that case we may take \(X=\pi^{c_L}t\). The top residue is a fixed unit times the \(p^L\)th power of the residue of \(t\), which ranges over the finite field. The case \(L=0\) is immediate.
\end{proof}

For a concrete contrast, take \(K=\mathbb Q_p\) and \(L=1\). The chain has \(p\) field-valued points, yet every integral lift has both entries zero modulo \(p\). At \(L=1\) over a field of ramification index \(p\), the top residue of an integral truncation is arbitrary. It must still vanish if the truncation lifts integrally to all degrees. The calculations use the product decomposition of the underlying schemes and make no claim of a direct product decomposition of the group law.

The same counts apply to a family of unscaled associators at a fixed nonzero parameter satisfying \(v(\lambda)\ge\sigma\), with the closure taken over \(\mathcal O\). Indeed the base point \(\Phi_0(\lambda x,\lambda y)\) is integral by Corollary~\ref{cor:lambda}. Acting on it and recovering the transporter are inverse polynomial maps in the unscaled coefficients, integral over \(\mathcal O\). They therefore identify the two closures before every reduction, including at finite levels.

\subsection{The scheme image at all finite precisions}

The counts just obtained describe images on points. The scheme image also sees nilpotents invisible over a field. The full calculation generalizes Corollary~\ref{cor:frob}. Allow any sequence \(W\) satisfying Corollary~\ref{cor:any}, and define
\[
 F_L(a)=\sum_{j=1}^L\left\lfloor\frac a{p^j}\right\rfloor,\qquad
 B_N(\alpha)=\sum_i\left(\alpha_i v_p(W(m_i))+F_{L_i}(\alpha_i)\right)
\]
for multi-indices in the coordinates of weights at most \(N\). There is no bound on the total degree of a coordinate polynomial on the finite model.

\begin{proposition}\label{prop:schemeimage}
Over \(B_h\), the ideal of the scheme-theoretic image of
\(\mathcal H_N\to\mathcal G^W_N\) consists of the polynomials
\(\sum_\alpha t_\alpha U^\alpha\) satisfying
\[
 w(t_\alpha)+e B_N(\alpha)\ \ge\ h\quad\text{for each }\alpha .
\]
In particular, in the residue field its equations are \(U_i=0\) when \(p\mid W(m_i)\), and \(U_i^p=0\) when \(p\nmid W(m_i)\) and \(pm_i\le N\). There is no condition on the other variables.
\end{proposition}
\begin{proof}
Scaling the word functions induces this morphism and sends \(U_i\) to \(W(m_i)X_i\). For a single factor write \(a=\sum_{j=0}^L a_jp^j\) with \(0\le a_j<p\) for \(j<L\) and unrestricted \(a_L\). The reduced basis in Proposition~\ref{prop:chain} contains the monomial
\[
 \prod_j y_j^{a_j}=p^{-F_L(a)} X^a ,
\]
since interchanging the sums in the definition of \(F_L\) gives \(\sum_j a_j d_j\). Thus the map is diagonal between free modules on their respective monomial bases, with diagonal valuations \(e B_N(\alpha)\). The bases remain free after tensoring with \(B_h\). The asserted kernel and residue-field equations follow.
\end{proof}

For instance when \(W=D\) and \(N\ge p(p-2)\) the image in the residue field has length \(p^{R_{p-2}}\), but just one geometric point. Here and below \(R_j=0\) for \(j<3\). This is the finite infinitesimal group described in Corollary~\ref{cor:frob}. The top affine lines in Proposition~\ref{prop:chain} are not detected by this image in high weights.

\section{Two integral forms of the algebra of distributions}\label{sec:dual}

There is a complementary explanation of the scaling calculation using differential operators at the identity. It separates the integral Lie lattice from the factorials introduced by a smooth group model. We use the graded dual, so all assertions are finite in any given weight. No completion of a dual tensor product is needed.

Let \(A\) be the direct limit by truncation of the coordinate rings of \(\mathcal H_N\), and \(A_W\) the corresponding ring for \(\mathcal G^W_N\). The transition maps on rings are inclusions. Put
\[
 A^\circ=\bigoplus_{d\ge0}\operatorname{Hom}_{\mathbb Z}(A_d,\mathbb Z)
\]
and similarly for \(A_W\). The action and group law respect weight. These duals are Hopf algebras, with multiplication defined by evaluating two functionals successively against group multiplication. Their homogeneous pieces are free of finite rank. We use the same symbol \(e_i\) for a basis element of \(\Lambda_{m_i}\) and the derivative at zero of the rational curve \(t\mapsto\exp_G(t e_i)\), considered as a functional on rational functions regular at the identity.

Order products so that the product of the one-parameter subgroups, written from left to right in that product order, is the group point in the chosen separate exponential chart. For a left action this order reverses the order in which the factors were successively applied to \(1\). Write \(e^\alpha\) for the resulting ordered monomial of derivatives, with no factorials in its definition. Set \(\Lambda=\bigoplus_{m\ge3}\Lambda_m\), equipped with the bracket obtained from the infinitesimal action. The formulas for \([L_\psi,L_\phi]\) show that \(\Lambda\) is closed under this bracket.

\begin{theorem}\label{thm:dual}
Inside the common rational graded dual the integral forms are given by
\begin{align*}
 A^\circ&=U_{\mathbb Z}(\Lambda)=\bigoplus_\alpha \mathbb Z e^\alpha,\\
 A_W^\circ&=\bigoplus_\alpha\mathbb Z\,
 \frac{e^\alpha}{\prod_i W(m_i)^{\alpha_i}\alpha_i!}.
\end{align*}
In each weight \(d\), the cokernel of \(A^\circ\to A_W^\circ\) is the direct sum of the cyclic groups
\[
 \mathbb Z\Big/\left(\prod_i W(m_i)^{\alpha_i}\alpha_i!\right)\mathbb Z,
 \qquad \sum_i m_i\alpha_i=d .
\]
\end{theorem}
\begin{proof}
Use the polynomial coordinates of the separate exponential chart. For any coordinate function \(f\), differentiation along the ordered product gives
\[
 \langle e^\alpha,f\rangle
   =\left(\prod_i\alpha_i!\right)[X^\alpha] f .
\]
To see this directly, the functional \(e_i^a\) evaluates the mixed first derivatives on a product of \(a\) one-parameter factors. Their parameters add, giving exactly the ordinary \(a\)th derivative. Concatenating blocks in product order proves the identity without taking a logarithm of the whole group.

The divided monomials \(X^\alpha/\prod_i\alpha_i!\) form a basis of \(A\) by Proposition~\ref{prop:unscaled}. Hence \(e^\alpha\) form the dual basis. The commutator of the tangent functionals is the group Lie bracket, either by differentiating the group commutator or by the faithful action \(T_g\). This gives a map from the enveloping algebra. Reordering adjacent factors with their bracket shows that its ordered monomials span, and their dual pairing proves independence. This is the Poincar\'e--Birkhoff--Witt argument in these coordinates, compare \cite{Rinehart}. For \(A_W\) the monomials \(\prod_i(W(m_i)X_i)^{\alpha_i}\) are a basis by Proposition~\ref{prop:arbitrary-model}, giving the second description. The diagonal quotients give the cokernel.
\end{proof}

The answer gives cyclic summands in a specified basis, without claiming that they are ordered by divisibility. It is independent of arbitrary rational normalizations of distinguished odd Lie generators. For this reason the saturated word lattice is essential. Choosing a proper finite-index sublattice in any one degree would already change the linear summands.

\subsection{Primitive distributions at a prime}

For a Hopf algebra over a ring \(R\), a primitive element \(a\) satisfies \(\Delta a=a\otimes1+1\otimes a\). The following difference between the two integral forms persists even over nonreduced bases. For a prime \(\ell\), put \(R[\ell]=\{r\in R\mid\ell r=0\}\).

\begin{proposition}\label{prop:primitives}
For every commutative ring \(R\), the primitive submodules after tensoring with \(R\) are
\begin{align*}
 \operatorname{Prim}(A^\circ\otimes R)
  &=\bigoplus_i R e_i\
   \oplus\bigoplus_{\ell\ {\rm prime},\,j\ge1,\,i}
        R[\ell]\,e_i^{\ell^j},\\
 \operatorname{Prim}(A_W^\circ\otimes R)
  &=\bigoplus_i R\,(e_i/W(m_i)).
\end{align*}
The symbols in parentheses in the second formula mean integral basis vectors of the indicated form before base change.
\end{proposition}
\begin{proof}
In the first basis,
\[
 \Delta e^\alpha
 =\sum_{\beta+\gamma=\alpha}
 \left(\prod_i\binom{\alpha_i}{\beta_i}\right)e^\beta\otimes e^\gamma .
\]
All factors retain their order in each tensor component. A term with at least two distinct indices has a proper splitting of coefficient one, obtained by assigning one entire index to the first tensor factor. No other monomial can cancel that splitting. For a single index of exponent \(a>1\), the coefficient must annihilate the greatest common divisor of the interior binomial coefficients.

That gcd is \(\ell\) if \(a\) is a power of a prime \(\ell\), and one otherwise. Indeed in characteristic \(\ell\) factor \((1+t)^a\) into \(\prod_j(1+t^{\ell^j})^{a_j}\) using the digits of \(a\). All interior coefficients vanish precisely for a single digit equal to one. For \(a=\ell^j\), the binomial coefficient with lower index \(\ell^{j-1}\) has valuation exactly one by Legendre's formula. Finally a constant primitive must be zero. This proves the first formula. In the second ordered basis all the binomial coefficients in the coproduct cancel against the factorials. Every nonlinear monomial therefore has a proper splitting with coefficient one.
\end{proof}

In particular, over \(\mathbb F_p\) the new primitives on the unscaled side occur in exactly the weights \(p^j m_i\). In the finite model, the dual of the tangent space at the identity of a chain is spanned by the classes of \(y_0,\ldots,y_L\), since the chain equations have zero linear part modulo \(p\). Passing through the truncations recovers the same weight count. On the smooth side the only primitive generators are linear. The comparison is compatible with the residue equations in Proposition~\ref{prop:schemeimage}.

\section{Carrying in the special fibres}\label{sec:reduction}

Fix a prime \(p\) and put
\[
 \ell_p(m)=m-(p-1)q_p(m)+s_p(q_p(m)),\qquad
 L_p(N)=\max_{0\le m\le N}\ell_p(m).
\]
These are digit sums with a first digit of radix \(p-1\) followed by base \(p\) digits. At \(p=2\) the first digit is identically zero.

\begin{theorem}\label{thm:carry}
For every commutative \(\mathbb F_p\)-algebra \(B\), the group \(\mathcal G^D_N(B)\) has nilpotence class at most \(L_p(N)\). Its exponent divides every \(p^a>L_p(N)\). In particular the class is \(O_p(\log(N+1))\).
\end{theorem}
\begin{proof}
If \(m=\sum_i m_i\), then
\[
 \frac{D(m)}{\prod_i D(m_i)}
\]
is a unit at \(p\) precisely when the addition is carry free. A carry in the first digit increases \(q_p(m)\) beyond the sum of the \(q_p(m_i)\), so already the linear term in \(a_p\) gives positive valuation. Without such a carry the remaining valuation is that of a multinomial coefficient, zero precisely for carry-free addition by Legendre's formula. In the unit case \(\ell_p(m)=\sum_i\ell_p(m_i)\).

Consider \(T_g\) on the free module of truncated series in scaled word coordinates, including the empty word. Its matrix entries are integral polynomials in the scaled coefficients of \(g\), by the same weighted substitution as before, and the representation is faithful since \(T_g1=g\). For input a single scaled basis vector of length \(d\), each term in the length \(m\) output of \(T_g-1\) uses at least one positive degree coefficient of \(g\). If their lengths are \(n_1,\ldots,n_s\), it carries the factor
\[
 \frac{D(m)}{D(d)\prod_i D(n_i)},\qquad m=d+\sum_i n_i .
\]
Thus a surviving term raises \(\ell_p\) by at least one. Matrices raising \(\ell_p\) by at least \(i\) form spaces \(J_i\) with \(J_i J_j\subset J_{i+j}\) and \(J_{L_p(N)+1}=0\). In the group \(1+J_1\) one has \([1+J_i,1+J_j]\subset 1+J_{i+j}\) by multiplication modulo \(J_{i+j}\). Moreover \((1+A)^{p^a}=1+A^{p^a}\). These facts prove both assertions. The logarithmic estimate follows by counting digits.
\end{proof}

\subsection{The group over a ring killed by a prime power}

A carry also measures how long an iterated operation can survive when \(p\) is nilpotent. For \(m=\sum_i m_i\) let \(r(m)=m-(p-1)q_p(m)\) and
\[
 c_0=q_p(m)-\sum_i q_p(m_i)
     =\frac{\sum_i r(m_i)-r(m)}{p-1}.
\]
Let \(a=a_p(m)-\sum_i a_p(m_i)\). Subtracting the digit formulas for \(a_p\) gives
\begin{equation}\label{eq:carry-cost}
 \sum_i\ell_p(m_i)-\ell_p(m)=(p-1)a-c_0\le(p-1)a .
\end{equation}
For example at two the first digit carries no information and the cost is exactly the fall in the ordinary binary digit sum.

\begin{theorem}\label{thm:thick}
Let \(B\) be a commutative ring with \(p^h B=0\), \(h\ge1\), and let \(N\ge3\). Set \(L=L_p(N)\). Then
\[
 \begin{split}
 \operatorname{class}\mathcal G_N^D(B)&\le
  \min\{\lfloor N/3\rfloor,L+(p-1)(h-1)\},\\
 \exp\mathcal G_N^D(B)&\mid
 p^{h+\lfloor\log_p(\min\{L,\lfloor N/3\rfloor\})\rfloor}.
 \end{split}
\]
The exponent here means a common exponent of all elements, including when \(B\) is infinite. If \(B\) has characteristic precisely \(p^h\), the exponent is a multiple of \(p^h\).
\end{theorem}
\begin{proof}
Again use the scaled representation. Let \(J\) be the nonunital algebra of matrices generated over \(B\) by all \(T_g-1\). An entry of a product of \(j\) such differences, from a word of degree \(d\) to one of degree \(m\), is a sum of terms divisible by
\[
 D(m)\Big/\left(D(d)\prod_{\nu=1}^s D(n_\nu)\right),
 \qquad s\ge j,\quad m=d+\sum_\nu n_\nu,\quad n_\nu\ge3.
\]
Indeed the intermediate scaling factors telescope. In particular the entry is zero for \(3j>N\). Otherwise \eqref{eq:carry-cost} bounds its divisibility below by \(p^{b(j)}\), where
\[
 b(j)=\max\left\{0,\left\lceil\frac{j-L}{p-1}\right\rceil\right\}.
\]
It follows that \(J^j=0\) for \(j>L+(p-1)(h-1)\). The commutator calculation for \(1+J\) gives the asserted class bound.

For the exponent put \(t=\lfloor\log_p L\rfloor\). Then \(v_p(j)-b(j)\le t\). In fact, if \(v_p(j)=t+a\) for \(a\ge1\), then
\[
 j-L\ge p^{t+1}(p^{a-1}-1)+1>(p-1)(a-1),
\]
so \(b(j)\ge a\). Also \(v_p(j)\le\lfloor\log_p\lfloor N/3\rfloor\rfloor\) for any surviving term. Let \(k\) be the exponent of \(p\) on the right of the assertion. In \((1+A)^{p^k}\), the \(j\)th term for \(1\le j\le p^k\) has valuation at least \(k-v_p(j)+b(j)\) whenever \(A^j\ne0\), since
\(j\binom{p^k}{j}=p^k\binom{p^k-1}{j-1}\).
Thus all positive terms vanish. Finally a single degree-three exponential with scaled parameter \(u\) is a homomorphism from the additive group with injective coordinate \(u\), by the one-parameter law and integral triangular extraction. Taking \(u=1\) gives the last assertion.
\end{proof}

For \(B=\mathcal O/\pi^s\) we may use \(h=\lceil s/e\rceil\). At fixed \(p,s\) the exponent bound grows at most logarithmically in \(N\), whereas the nilpotence of an arbitrary unitriangular action with steps of ordinary degree three would give only a linear bound for that exponent.

\subsection{Congruence subgroups before reduction}

For comparison with the finite quotients we describe the deeper congruence groups over \(\mathcal O\). The exponential estimates are in the spirit of Lazard's theory \cite{Lazard}. In this setting a direct matrix computation gives constants independent of \(N\). Retain \(G_N=\mathcal G_N^D(\mathcal O)\) and write
\[
 G_N(t)=\ker\left(G_N\to\mathcal G_N^D(\mathcal O/\pi^t)\right),\qquad
 \mathfrak l_N=
 \bigoplus_{3\le m\le N}D(m)^{-1}(\Lambda_m\otimes\mathcal O)
 \quad(t\ge1).
\]
The summands are Lie lattices taken together under the graded bracket, with degrees greater than \(N\) discarded. Write \(w_*(g,g')\) for the minimum valuation of the differences of the scaled word coefficients, using \(w(\pi)=1\). Use the same definition on the Lie algebra. In either space, replacing the coefficients by the scaled parameters in a triangular chart gives the same minimum, since the two conversions are integral polynomials.

\begin{theorem}\label{thm:congruence}
For \(t\ge1\) and \(t\ge e/(p-1)\), exponential and logarithm induce inverse isometries
\[
 \pi^t\mathfrak l_N\ \longleftrightarrow\ G_N(t)
\]
for the metrics defined by \(w_*\), compatible with every truncation. For \(a\ge1\), the map \(g\mapsto g^{p^a}\) is a bijection of \(G_N(t)\) onto \(G_N(t+ae)\). If \(s>t\), then
\[
 |G_N(t)/G_N(s)|=Q^{(s-t)R_N},\qquad
 \exp(G_N(t)/G_N(s))=p^{\lceil(s-t)/e\rceil}
\]
when \(R_N>0\).
\end{theorem}
\begin{proof}
On the scaled word module the matrices of \(T_g\) have entries integral polynomial in the scaled coordinates, and the column of \(1\) recovers them. Thus the minimum valuation of the entries of \(T_g-T_{g'}\) equals \(w_*(g,g')\). The same argument for \(L_\psi\) and its constant column identifies \(\mathfrak l_N\) with the intersection of the rational representation of the Lie algebra over \(K\) with integral matrices. Here one uses saturation of every \(\Lambda_m\), and the word calculation with a single Lie coefficient for integrality.

For strictly degree-raising matrices all powers in \(\exp\) and \(\log\) are finite after truncation. For a matrix with entries in \(\pi^t\mathcal O\), the \(j\)th summand has valuation at least \(jt-e v_p(j!)\) in the exponential and \(jt-e v_p(j)\) in the logarithm. Both bounds are at least \(t\). For two such matrices whose difference has valuation \(b\), the telescoping formula for a difference of powers replaces \(jt\) by \(b+(j-1)t\), so both maps are nonexpanding. Their composition in either order is the identity, which gives isometry even at equality in the threshold. In characteristic zero the matrix exponential and logarithm restrict to the group and its Lie algebra by the prounipotent action. The integral intersection statements give the desired restriction over \(\mathcal O\).

Under these bijections \(p^a\)th powering is multiplication by \(p^a\). The count follows from the scaled chart, or the isometries. To see exactness of the exponent take an element of Lie valuation exactly \(t\). Its \(p^a\)th power has group valuation \(t+ae\), and so belongs to \(G_N(s)\) exactly when \(t+ae\ge s\).
\end{proof}

For all positive \(t,u\), even below the exponential threshold, one has
\[
 [G_N(t),G_N(u)]\subset G_N(t+u),\qquad
 G_N(t)/G_N(t+1)\simeq \mathfrak l_N/\pi\mathfrak l_N
\]
as additive groups for the second assertion. Indeed the chart parametrizes every vector of first-order increments and products add these increments. The matrix commutator at level \(t+u\) is the commutator of the two first-order increments, since all higher terms have at least one further factor of \(\pi\). Thus the associated graded bracket is induced by the Lie bracket on \(\mathfrak l_N\). In particular, for homogeneous unscaled integral basis vectors \(a\in\Lambda_i\), \(b\in\Lambda_j\), the bracket of their scaled tangent vectors is
\[
 \left[\frac a{D(i)},\frac b{D(j)}\right]
 =\frac{D(i+j)}{D(i)D(j)}\,\frac{[a,b]}{D(i+j)}
 \qquad(i+j\le N).
\]
Every carry in the addition of \(i,j\) kills this bracket on the associated graded over the residue field. This gives a Lie-theoretic instance of the matrix estimate of Theorem~\ref{thm:thick}, which itself also controls noninfinitesimal elements.

\section{How frequent are the sharper bounds?}\label{sec:index}

Over \(\mathbb Q_p\), maximizing the radius does not enforce the exact even denominators. In fact the proportion of radius-maximizing points that satisfy the bounds \(a_p\) tends to zero through finite truncations. We compute this proportion and, with a specified recent input on the ranks, describe its oscillation.

\subsection{Index and measure}

Fix \(p\) and use the integral closures over \(\mathbb Z_p\) scaled in degree \(m\) respectively by \(p^{a_p(m)}\) and \(p^{b_p(m)}\). Here \(b_p(0)=0\), and for \(m>0\) the exponent \(b_p(m)=\lfloor \sigma m-\eta\rfloor\) is the natural bound of \cite{APS}. Denote the compact groups of their integral points, viewed inside the rational group through degree \(N\) over \(\mathbb Q_p\), by \(G_a(N)\) and \(G_b(N)\). We have \(a_p(m)\le b_p(m)\) for \(m>0\), by \eqref{eq:basecost}. In particular the base point is allowed for both. The proof of Theorem~\ref{thm:models} applies to the larger bound as well. Indeed
\[
 b_p(i+j)\ge b_p(i)+b_p(j),\qquad
 b_p(jm)\ge j b_p(m)+v_p(j!)
\]
for positive indices, the second inequality following from \(v_p(j!)\le(j-1)\eta\).

\begin{theorem}\label{thm:index}
Put
\[
 E_p(N)=\sum_{m\le N}r_m\bigl(b_p(m)-a_p(m)\bigr).
\]
Then \([G_b(N):G_a(N)]=p^{E_p(N)}\). The proportion of the \(a_p\)-bounded torsor inside the \(b_p\)-bounded torsor, for the invariant probability measure, is \(p^{-E_p(N)}\). It tends to zero as \(N\to\infty\). In the inverse limit the smaller torsor has measure zero in the larger one.
\end{theorem}
\begin{proof}
In the common rational chart the coordinates are independently in \(p^{-a_p(m_i)}\mathbb Z_p\) and \(p^{-b_p(m_i)}\mathbb Z_p\), respectively. Translation by a fixed group point adds to each coordinate a function of the lower coordinates and a constant. This follows by taking the leading additive term in the action one degree at a time, with a polynomial inverse, as in Theorem~\ref{thm:models}. Thus product measure on the parameter box is invariant, either by repeated translation invariance of additive Haar measure or by uniform counting at every finite precision. The ratio of the volumes gives the index. The same calculation applies to the torsors by translation from the base point.

For infinitely many odd \(m\) the difference \(b_p(m)-a_p(m)\) is positive. For instance, take \(m=(p-1)p^k-1\) with \(k\) large. Then \(q_p(m)=p^k-1\), and by \eqref{eq:basecost},
\begin{equation}\label{eq:digitgap}
 b_p(m)-a_p(m)=
 \left\lfloor\sigma r(m)+\frac{s_p(q_p(m))-1}{p-1}\right\rfloor ,
\end{equation}
where \(r(m)\) is the remainder defined above. The digit sum is \(k(p-1)\). Lemma~\ref{lem:support} gives \(r_m>0\) at these weights. Hence \(E_p(N)\) increases without bound. The inverse limit of the larger groups has the consistent product probability measure, and the smaller torsor is the decreasing intersection of the corresponding cylinder events. Continuity of measure from above proves the assertion.
\end{proof}

One may make the comparison using the even torsor alone. For odd \(p\) use the even weights \(m=(p-1)(p^k-1)\), and at two use \(m=2^k-2\). Their digit sums in \eqref{eq:digitgap} tend to infinity. Their ranks are positive by Lemma~\ref{lem:support} for large \(k\). The same proof therefore gives measure zero in the even case. For this comparison the coordinate box for the larger group corresponds exactly to even radius-maximizing associators by Corollary~\ref{cor:natural}.

\subsection{The effect of the rational rank formula}

Here we isolate a further input. Brown's theorem on mixed Tate motives \cite{Brown} supplies the motivic lower bound on the dimensions. The manuscripts presenting proofs of the rational freeness assertion of the Deligne--Drinfeld conjecture include \cite{OpenDD,Will}, with an alternative route by confluence in \cite{Hirose} using the pentagon characterization of \cite{FurCon}. In particular \cite[Theorem 1.1]{Will} states the complementary upper bound in terms of the free Lie algebra. For transparency we take the rank identity itself as the stated hypothesis of the next result. No other result in this paper requires this input.
\begin{equation}\label{eq:ranks}
 \prod_{m\ge3}(1-u^m)^{-r_m}=\frac{1-u^2}{1-u^2-u^3}.
\end{equation}
Indeed a free Lie algebra on one generator in each odd weight at least three has enveloping algebra the tensor algebra on those letters, whose series is
\((1-u^3/(1-u^2))^{-1}\). The ordered monomial basis gives the product on the left. This identification concerns rational dimensions. It asserts nothing about the indices of integral Lie sublattices in the word lattice.

\begin{theorem}\label{thm:oscillation}
Assuming \eqref{eq:ranks}, let \(\theta>1\) be the real root of \(t^3-t-1=0\). Then
\[
 r_N\sim\frac{\theta^N}{N},\qquad
 R_N\sim\frac{\theta}{\theta-1}\frac{\theta^N}{N}.
\]
For each fixed prime the logarithm of the index in Theorem~\ref{thm:index} satisfies
\[
 \liminf_{N\to\infty}\frac{E_p(N)}{R_N\log_p N}=0,\qquad
 \limsup_{N\to\infty}\frac{E_p(N)}{R_N\log_p N}=1 .
\]
\end{theorem}
\begin{proof}
Let \(\theta_1=\theta,\theta_2,\theta_3\) be the three roots of \(t^3-t-1\). The two nonreal roots have modulus \(\theta^{-1/2}\) by their product. Comparing logarithms in \eqref{eq:ranks} gives
\[
 \sum_{m\mid N}m r_m
 =\theta_1^N+\theta_2^N+\theta_3^N-1-(-1)^N .
\]
Every proper divisor is at most \(N/2\). Since all ranks are nonnegative, the same formula bounds the total contribution of the proper divisors by \(O(\theta^{N/2}+N)\), proving the first asymptotic. Summation gives the second by comparison of the last terms with a geometric series. More explicitly the terms below \(N/2\) are negligible, and for \(0\le j\le N/2\) the ratio \(r_{N-j}/(\theta^N/N)\) is bounded by a constant times \(\theta^{-j}\) and tends to \(\theta^{-j}\) for every fixed \(j\).

By \eqref{eq:digitgap}, \(0\le b_p(m)-a_p(m)\le\log_p N+O_p(1)\) uniformly for \(1\le m\le N\). Moreover the weights \(N-j\) for fixed \(j\ge0\) have limiting mass \((1-\theta^{-1})\theta^{-j}\) under the probabilities \(r_m/R_N\). These masses sum to one. Thus, to obtain either extreme in the theorem, it suffices to find a subsequence for which every fixed \(j\) gives that limit for the gap at \(N-j\) divided by \(\log_p N\).

Take \(N=(p-1)p^k-1\). For fixed \(j\), \(q_p(N-j)=p^k-c_j'\) for a positive integer \(c_j'\) independent of \(k\). Its digit sum is \(k(p-1)-s_p(c_j'-1)\), by digitwise complementation. The normalized gap tends to one. For the other extreme use \(N=(p-1)p^k+k^2\). Now \(q_p(N-j)=p^k+O_p(k^2)\) with nonnegative increment for large \(k\), and its digit sum is \(O_p(\log k)\). This gives zero and proves the two limits.
\end{proof}

The variation in this index is compatible with the monotonicity of \(E_p(N)\). Adding even a short run of degrees with few carries changes the relative size of the earlier terms because the numbers of independent coordinates increase exponentially under \eqref{eq:ranks}.

\section{Crossing differences of the Kontsevich integral}\label{sec:knots}

Let \(C_n\) be the rational space of chord diagrams of degree \(n\) on an oriented circle modulo the four-term and one-term relations. Denote by \(C_n^{\mathbb Z}\) the image of integral combinations of diagrams in \(C_n\). This convention requires no torsion-freeness assertion about an integral presentation. The connected sum product respects these lattices.

For an oriented unframed knot \(K\), let \(I(K)\) denote the Kontsevich invariant in the conventions of \cite[\S5]{APS}, and set
\[
 Z(K)=I(K)I(O)^{-1}
\]
for the unknot \(O\). We use the associator construction of Le and Murakami \cite{LM}, in its unframed form as summarized in \cite[Theorem 5.2]{APS}. Earlier denominator estimates include \cite{Le} and \cite[Theorem 5.3]{APS}. Write \(\Delta^r\) for an alternating sum over the positive and negative resolutions of \(r\) selected crossings, with the positive resolution taken first in each difference. Let \(T\) be the right-handed trefoil and \(c_2(K)=[z^2]\nabla_K(z)\) the second Conway coefficient.

\begin{theorem}\label{thm:knot}
For \(J=I\) or \(J=Z\), the degree \(n\) component satisfies
\[
 \Delta^r J_n\in D(n-r)^{-1} C_n^{\mathbb Z}\qquad(0\le r\le n)
\]
and \(\Delta^r J_n=0\) for \(r>n\). Consequently
\begin{align*}
 D(n-2)Z_n(K)&\in C_n^{\mathbb Z} &&(n\ge2),\\
 D(n-3)\bigl(Z_n(K)-c_2(K)Z_n(T)\bigr)&\in C_n^{\mathbb Z} &&(n\ge3).
\end{align*}
\end{theorem}
\begin{proof}
Choose the rational associator of Theorem~\ref{thm:sharp}. In the construction one decomposes a Morse diagram, with parentheses on strands, into extrema, crossings and reassociations. Reassociation contributes \(\Phi\) or \(\Phi^{-1}\) on horizontal chords, crossings contribute \(\exp(\pm t/2)\) with \(t\) a single chord, and bare extrema have degree zero. Replacing a strand by a block sums chords over its strands, and orientation changes supply signs. Thus these operations are integral on diagrams before passage to the quotient. All resolutions of the selected crossings admit the same decomposition away from the crossing signs. The Morse normalization of \cite[\S5]{APS} multiplies by the inverse of a fixed decorated diagram to the power given by the number of maxima. This factor is common to the resolutions.

The associator and its inverse are \(D\)-bounded. The ordinary crossing coefficients have the same bound since \(2^j j!\mid D(j)\). For odd primes this follows from \(v_p(j!)\le\lfloor j/(p-1)\rfloor\), and at two the valuations agree. Products preserve the bounds, as does inversion at constant term one. In particular both the Morse correction and \(I(O)^{-1}\) are bounded.

At a selected crossing the alternating difference contributes, up to orientation,
\[
 \exp(t/2)-\exp(-t/2)
 =\sum_{a\ge0}\frac{t^{2a+1}}{2^{2a}(2a+1)!}.
\]
The denominator of the coefficient in degree \(2a+1\) divides \(D(2a)\). At two this uses \(v_2((2a+1)!)=v_2((2a)!)\), and at odd primes it uses \(v_p((2a+1)!)\le\lfloor 2a/(p-1)\rfloor\). Multilinearity replaces all \(r\) selected factors by their differences. Their degrees are positive, and subtracting one from each selected degree leaves a total of \(n-r\). Equation~\eqref{eq:super} for \(D\) proves the first assertions.

We recall the low-order finite type argument with coefficients in an arbitrary abelian group \(A\). If all \((s+1)\)-fold differences of a knot invariant vanish, its \(s\)-fold difference depends only on the chord diagram of the marked double points. Indeed switching another crossing leaves this difference unchanged. Two realizations of the same chord diagram can be related by such changes and isotopies. To see this, place their double points and small neighborhoods in the same standard positions. The remaining arcs with fixed endpoints are homotopic relative to their ends in the complement of the open balls, which is simply connected. A generic homotopy of these arcs has only isolated transverse crossing events, giving the required changes. A chord with adjacent ends can be realized by a small kink, whose two resolutions are isotopic.

For \(s=1\) the only diagram has adjacent ends, so the invariant is constant by unknotting with crossing changes. For \(s=2\) only the interlaced diagram can contribute. The Conway skein identity
\(\nabla_+-\nabla_-=z\nabla_0\) gives zero third differences for \(c_2\) and second difference one on the interlaced diagram. Indeed smoothing both crossings there gives one component with constant coefficient one. Also \(c_2(O)=0\) and \(c_2(T)=1\), the latter by smoothing a positive trefoil crossing to the positive Hopf link, whose polynomial is \(z\). Thus subtracting \(c_2\) times the value of the interlaced difference gives an invariant with zero second differences. Every invariant \(f\) with zero third differences and \(f(O)=0\) therefore satisfies \(f(K)=c_2(K)f(T)\).

Apply these two conclusions to the class of \(Z_n(K)\) in the additive quotient \(C_n/(D(n-s-1)^{-1} C_n^{\mathbb Z})\) for \(s=1,2\), respectively. The required higher differences vanish by the bound already proved, and \(Z(O)=1\).
\end{proof}

\begin{corollary}
Let \(p\) be a prime, \(k\ge1\), \(n=k(p-1)+2\) and \(a=k+v_p(k!)\). In \(C_n^{\mathbb Z}\otimes\mathbb Z_p\) one has
\[
 p^a Z_n(K)\equiv c_2(K)\,p^a Z_n(T)\pmod {p^{1+v_p(k)}} .
\]
\end{corollary}
\begin{proof}
The last two bounds in Theorem~\ref{thm:knot} have \(p\)-exponents \(a_p(n-2)=a\) and \(a_p(n-3)=a-1-v_p(k)\), respectively.
\end{proof}

\begin{corollary}
The last two denominator bounds of Theorem~\ref{thm:knot} and the trefoil congruence also hold with $Z_n$ replaced throughout by the degree $n$ component of $\log Z$.
\end{corollary}
\begin{proof}
Write $Y=Z-1$. The one-term relation gives $Y_1=0$. A nonlinear term of the logarithm with $j\ge2$ factors of degrees $n_i\ge2$ summing to $n$ has denominator dividing
\[
 j\prod_i D(n_i-2)\mid D(n-3).
\]
Indeed $j\mid D(2j-3)$, since for every $p$ we have $v_p(j)\le v_p(j!)\le\lfloor(j-1)/(p-1)\rfloor$ and $j-1\le2j-3$. Apply \eqref{eq:super}. Thus $\log Z$ and $Z$ agree in positive degree $n\ge3$ modulo $D(n-3)^{-1}C_n^{\mathbb Z}$, and their degree two parts coincide.
\end{proof}

\subsection{All crossing differences of the logarithm}

The denominators introduced by the logarithm can be absorbed even when the number of selected crossings grows with the degree. The point is that a crossing repeated in a product saves degree twice, although the final alternating difference requires it only once.

Let \(\mathcal C=\prod_{n\ge0} C_n\) with its connected sum product. This is a commutative degree-complete algebra. Consider formal series
\[
 F(u)=\sum_{j\ge1} b_j\,\frac{u^j}{j!},\qquad b_j\in\mathbb Z .
\]
In particular \(F(u)=\log(1+u)\) is allowed. For \(r\ge0\) put \(s(r)=\max(2,r)\).

\begin{theorem}\label{thm:knot-functions}
For every such \(F\) the invariant \(J=F(Z-1)\) satisfies
\[
 \Delta^r J_n=0\quad(n<s(r)),\qquad
 D(n-s(r))\Delta^r J_n\in C_n^{\mathbb Z}\quad(n\ge s(r)).
\]
The same statement holds over \(\mathbb Z_p\) with the corresponding local lattices. In particular it applies to each divided power of \(\log Z\).
\end{theorem}
\begin{proof}
At the chosen crossings use commuting variables \(z_1,\ldots,z_r\) with \(z_i^2=z_i\), taking values zero and one for the negative and positive resolutions. Every \(\mathcal C\)-valued function on the resolution cube has a unique expansion in \(z_S=\prod_{i\in S}z_i\), \(S\subseteq\{1,\ldots,r\}\). Its coefficient at \(S\) is the \(S\)-difference with the other variables set to zero, by inclusion-exclusion. In particular the coefficient at the full set is the desired difference.

Write \(Y=Z-1=\sum_S Y_S z_S\). For \(S=\emptyset\) or \(|S|=1\), Theorem~\ref{thm:knot} gives the degree shift two for \(Y_S\), including vanishing below degree two. For larger \(S\) the shift is \(|S|\) by the same theorem. On expanding \(Y^j/j!\) a contribution to the full coefficient is of the form
\[
 \prod_{S:a_S>0}\frac{Y_S^{a_S}}{a_S!},
 \qquad \sum_S a_S=j,\qquad
 \bigcup_{a_S>0}S=\{1,\ldots,r\}.
\]
For one of these terms let \(b=\sum_S a_S s(|S|)\). A degree \(n\) coefficient is zero if \(n<b\), and otherwise its denominator divides
\(D(n-b)\prod_S a_S!\) by \eqref{eq:super}. The shifts satisfy
\[
 b\ \ge\ s(r)+\sum_{a_S>0}(a_S-1).
\]
Indeed one copy of each participating subset covers all crossings and saves at least two degrees in total. Every further copy saves at least one. Since \(a!\mid D(a-1)\) for \(a\ge1\), the extra shifts pay the factorials. This proves the assertion for \(Y^j/j!\), and only finitely many \(j\) affect any fixed degree.

Finally, if \(F(0)=0\) has integral divided power coefficients then \(F(u)^k/k!\) has the same property. For the coefficient at \(u^d/d!\), group the ordered sizes of the \(k\) parts by multiplicities \(a_j\), where \(\sum_j j a_j=d\) and \(\sum_j a_j=k\). The integer multiplying \(\prod_j b_j^{a_j}\) counts partitions of a \(d\)-element set with \(a_j\) blocks of size \(j\). Apply this to \(F(u)=\log(1+u)\). All divisibilities persist after localization.
\end{proof}

\begin{corollary}\label{cor:interpolate}
For \(t\in\mathbb Z_p\) put \(Z^t=\exp(t\log Z)\) in the degree completion over \(\mathbb Q_p\). For \(n\ge s(r)\),
\[
 D(n-s(r))\,\Delta^r (Z^t)_n
 \in (C_n^{\mathbb Z}\otimes\mathbb Z_p)[t]
\]
as a polynomial in \(t\), and changing \(t\) by an element of \(p^h\mathbb Z_p\) changes the expression by an element of \(p^h(C_n^{\mathbb Z}\otimes\mathbb Z_p)\).
\end{corollary}
\begin{proof}
Expand in \(t\). Every positive coefficient before taking the difference is a divided power of \(\log Z\), and Theorem~\ref{thm:knot-functions} applies separately to each one. Evaluation of a polynomial with integral coefficients respects congruences.
\end{proof}

Thus the loss in precision that could arise from considering a polynomial merely integer-valued on the ordinary integers does not occur. In positive integral powers one can also interpret \(Z^t\) using the multiplicative normalization for connected sums. For this normalization and low-degree denominator computations see Willerton \cite[pp.~662--663]{Willerton}. There the possible factorial bound for the logarithm is discussed. Our estimate is different. For example, at two \(v_2(D(n-2))=n-2+v_2((n-2)!)\), which can exceed \(v_2(n!)\). The gain here is the shift for arbitrary crossing differences and the resulting congruences.

\subsection{The next congruence and the type-three invariant}\label{sec:type-three}

There is a second trefoil congruence one degree above the first at every odd prime. We give the integral argument, since the top differences will take values in quotients of rational vector spaces by lattices. The distinction between a rational basis of invariants and a formula valid for every abelian coefficient group matters here.

Use the Jones polynomial \(V\) with
\[
 V_O(q)=1,\qquad
 q^{-1}V_+(q)-q V_-(q)
  =(q^{1/2}-q^{-1/2})V_0(q).
\]
Let
\[
 v_3(K)=-\frac16 [u^3]V_K(e^u).
\]
This is the usual normalization with \(v_3(T)=1\), compare \cite{WillertonLow}. We recall the symbol argument for this normalization. For background on chord diagrams and weight systems see \cite{BN}.

\begin{lemma}\label{lem:type3}
The invariant \(v_3\) is integer-valued. If \(f\) is an invariant of oriented unframed knots with values in any abelian group, \(f(O)=0\), and \(\Delta^4 f=0\), there is an element \(b\) of that group such that
\begin{equation}\label{eq:orderthree}
 f(K)=c_2(K)f(T)+(v_3(K)-c_2(K))b .
\end{equation}
One can take \(b\) to be the third difference on the chord diagram whose intersection graph is a path.
\end{lemma}
\begin{proof}
We first check the integral relation on third differences. By the argument in Theorem~\ref{thm:knot} such a difference depends only on the chord diagram and vanishes for adjacent ends. The remaining diagrams up to cyclic relabelling are the path \(P\) and the triangle \(H\). Indeed fixing one chord, its shorter complementary arc contains one or two ends. In the first case avoiding adjacent ends forces the path, and in the second case either another chord has a shorter arc with one end or all pairs are opposite, giving the triangle.

The four-term relation gives \(f(H)=2 f(P)\), where the notation denotes the corresponding top differences. To spell out the signs, use a cyclic list of chord ends \(A C A C B\) and insert the missing \(B\) just before and just after each \(A\). The sum of the two before-minus-after differences is zero. The four resulting diagrams are, in order, one with adjacent ends, \(P,H,P\). This use of the four-term relation needs only integral addition. Indeed on three parallel oriented arcs let \(a,b,c\) denote the pure braid generators \(A_{12},A_{13},A_{23}\). The pure braid identity \(a b c=b c a\) follows from centrality of the full twist. Writing \(A'=a-1,\ B'=b-1,\ C'=c-1\) and expanding, one obtains
\[
 [A',B']+[A',C'] = B'C'A'-A'B'C'
\]
in the integral braid group ring, with additive commutators. Each generator minus one is a single crossing difference, by switching one of the two positive half twists in a conjugate of a squared braid generator. Insert the three arcs at the two ends of \(A\) and the fixed endpoint of \(B\), with the chord \(C\) supplied by one further crossing difference outside. The right side then has four differences and vanishes. The two commutators on the left place the end next to each end of \(A\) in turn, with the same before-minus-after order. This proves the required relation without division.

For the Jones polynomial the difference of the two resolutions is
\[
 V_+(e^u)-V_-(e^u)
  =(e^{2u}-1)V_-(e^u)
   +e^u(e^{u/2}-e^{-u/2})V_0(e^u).
\]
Thus four differences kill the cubic coefficient. In the third difference each selected crossing supplies to first order either a factor \(2u\) and a negative resolution or a factor \(u\) and a smoothing. The constant coefficient of \(V_L(e^u)\) for a link with \(l\) components is \((-2)^{l-1}\), by crossing changes at \(q=1\) and the disjoint circle rule from the skein identity. On \(P\), smoothing no crossings contributes \(8\), smoothing just one contributes \(-24\) in total, and smoothing two contributes \(2(1+1+4)=12\), since two pairs interlace and the third does not. Smoothing all three gives two components, contributing \(-2\), as seen by following the arcs in the cyclic word \(A B C A C B\). The sum is \(-6\), so \(v_3\) has symbol one on \(P\) and two on \(H\). The positive trefoil has polynomial \(q+q^3-q^4\), obtained by applying the skein equation to the closures of the positive two-strand braids with three and two crossings. This gives \(v_3(T)=1\).

The class of \(v_3\) in \(\mathbb Q/\mathbb Z\) now has zero third differences and vanishes on both \(O\) and \(T\), so it is zero by the order-two argument. For arbitrary \(f\) as in the statement, subtract the integer multiple \(v_3(K)b\). The remainder has zero third differences. Applying the same order-two argument proves \eqref{eq:orderthree}.
\end{proof}

\begin{theorem}\label{thm:knot-four}
Let \(J=Z\) or \(J=\log Z\), and write \(B_n\) for a third difference \(\Delta^3 J_n\) on any fixed realization of \(P\). For every \(n\ge4\),
\[
 D(n-4)\bigl(J_n(K)-c_2(K)J_n(T)
             -(v_3(K)-c_2(K))B_n\bigr)
 \ \in\ C_n^{\mathbb Z}.
\]
If \(p\) is odd, \(k\ge1\), \(n=k(p-1)+3\), \(a=k+v_p(k!)\), then
\[
 p^a J_n(K)\equiv v_3(K)\,p^a J_n(T)
 \pmod {p^{1+v_p(k)}(C_n^{\mathbb Z}\otimes\mathbb Z_p)} .
\]
\end{theorem}
\begin{proof}
In the quotient by \(D(n-4)^{-1}C_n^{\mathbb Z}\) the fourth differences vanish by Theorems~\ref{thm:knot} and~\ref{thm:knot-functions}. Lemma~\ref{lem:type3} proves the first assertion. Mirroring reverses the crossing signs, so the even associator calculation replaces every homogeneous degree \(d\) by its multiple \((-1)^d\). Indeed crossing exponentials acquire precisely these signs, the even reassociation factors are unchanged and the same operation respects the Morse and unknot normalizations. For the latter statement one may take the ratio of the decorations of a knot diagram and an unknot diagram with the same number of maxima, so that the common Morse factor cancels. This sign operation also commutes with the logarithm. Thus \(J_n(\overline T)=(-1)^n J_n(T)\), where \(\overline T\) denotes the mirror. The skein conventions give \(c_2(\overline T)=1\) and \(v_3(\overline T)=-1\).

For odd \(n\) the first assertion applied to \(\overline T\) gives
\(2(B_n-J_n(T))\in D(n-4)^{-1}C_n^{\mathbb Z}\). Localize at an odd prime to replace \(B_n\) by \(J_n(T)\). For the specified \(n\), the degree is odd and \(a_p(n-2)=a\), while \(a_p(n-4)=a-1-v_p(k)\). Multiplying by \(p^a\) proves the stated congruence of integral classes.
\end{proof}

In particular, for \(p\) odd the two consecutive degrees \(k(p-1)+2\) and \(k(p-1)+3\) have congruences at the same precision. Their trefoil multipliers are respectively \(c_2(K)\) and \(v_3(K)\). At two the factor \(2\) in the mirror argument cannot simply be cancelled, and the integral assertion with the path difference avoids that step.

These congruences are upper bounds on denominators. They do not assert nonvanishing of the trefoil class at the indicated precision. The exact lower bounds in Theorem~\ref{thm:sharp} concern the free word algebra, before diagram relations and knot normalization.

\end{document}